\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,geometry,microtype,booktabs,tikz,hyperref}
\usetikzlibrary{arrows.meta}
\hypersetup{hidelinks,pdfauthor={Klaus Jansen, Kiel University},pdftitle={A quasipolynomial-time approximation scheme for offline dynamic storage allocation}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\LL}{|I|}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{DOI:#1}}}
\title{A quasipolynomial-time approximation scheme for\\offline dynamic storage allocation}
\author{Klaus Jansen, Kiel University, Germany\\\href{mailto:kj@informatik.uni-kiel.de}{\texttt{kj@informatik.uni-kiel.de}}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
In offline dynamic storage allocation, each request must occupy one fixed
contiguous address interval throughout its prescribed lifetime. The objective
is to minimize the height of the address space required for all requests.
For arbitrary positive rational heights and unrestricted lifetimes, we
give a deterministic \((1+\varepsilon)\)-approximation algorithm in bit time
\(\LL^{O(1)}(n+2)^{f(1/\varepsilon)(1+\log\log(n+3))}\), where \(n\) is the
number of requests, \(\LL\) is the binary input length, $k=1/\varepsilon$, and
\(f(k)\le 2^{O(k)}k^{3k}\log^{7k}(2k)=k^{(3+o(1))k}\) as \(k\to\infty\). As a second result, if $L$ is the peak load, $h_{\max}$ the largest request height and $x=h_{\max}/L$, we construct a packing in polynomial time of height $L(1+O(x^{1/4}\sqrt{\log(2/x)}))$, improving the previously known exponent $1/7$. Height-dependent charges allow larger requests to share cells while retaining a small overflow load. The algorithm chooses a separate discretization
of addresses in each of logarithmically many rows. A dynamic program
over time intervals determines the placement of large requests and a
fractional assignment of small requests. Two weighted-median rules and
a compressed representation of rounded load profiles bound the number of
table entries. Deterministic rounding followed by repacking assigns a fixed
address to every request.
\end{abstract}

\section{Introduction}
In dynamic storage allocation (DSA), all requests are known in advance.
Request $i$ has positive rational height $h_i$ and a nonempty prescribed
half-open lifetime $I_i=[s_i,e_i)$. A placement assigns a single rational
bottom $y_i\ge0$. Whenever $I_i\cap I_j\ne\varnothing$, the intervals
$[y_i,y_i+h_i)$ and $[y_j,y_j+h_j)$ must be disjoint. The objective is
$\min\max_i(y_i+h_i)$, denoted by $\OPT$. Let $n$ be the number of
requests and put $N=n+2$. The empty input
has height zero; below we assume \(n\ge1\). Sorting endpoints partitions time into at most $2n$
elementary slots. The maximum simultaneous load
$L=\max_t\sum_{i:t\in I_i}h_i$ is called the peak load. It satisfies
\(L\le\OPT\le\sum_i h_i\le nL\): at any time the active requests
must use disjoint address intervals, and assigning every request its
own address interval of height \(h_i\) is always feasible. The problem
is geometrically equivalent to packing rectangles of fixed horizontal
coordinates into a horizontal strip of minimum height (Figure~\ref{fig:example}).
For an integral instance the decision problem is strongly NP-complete,
even if the heights belong to \(\{1,2\}\)~\cite[problem SR2]{gj}.
Consequently an FPTAS would imply \(\mathrm P=\mathrm{NP}\):
on these instances the optimum is an integer at most \(2n\), and an
approximation with \(\varepsilon<1/(2n)\) would return a height strictly below the integer optimum plus one; taking its integer part recovers the exact optimum.

The optimum is attained. Indeed, a feasible placement orders every
pair of time-overlapping requests by address; these orders form a
directed acyclic graph. For a fixed acyclic orientation, the minimum
feasible address of each job is the maximum sum of heights along a path
ending immediately before that job. This gives a rational feasible packing
of minimum height for that orientation. There are finitely many
orientations. The same argument shows integrality for integral heights.

We assume that the endpoints and heights are given in binary as
rationals. Let $I$ be the encoded instance and $\LL$ denote its total binary length including the
rational accuracy $0<\varepsilon\le1$. We count bit operations. All logarithms are to base two unless explicitly stated otherwise.
Write
$\Lambda=1+\lceil\log_2\log_2(n+3)\rceil$.
The notation \(O_a\) permits dependence only on \(a\). Put \(k=1/\varepsilon\).

\begin{theorem}\label{thm:main}
For unrestricted offline dynamic storage allocation there is a
deterministic algorithm returning a placement of height at most
$(1+\varepsilon)\OPT$ in time
\[
  \LL^{O(1)}(n+2)^{f(1/\varepsilon)\Lambda},
  \qquad f(k)\le 2^{O(k)} k^{3k}\log^{7k}(2k).
\]
The constant in the polynomial factor is independent of \(\varepsilon\).
For integral heights it can return integral addresses. Equivalently, for
\(n\ge4\) the time is \(\LL^{O(1)}n^{f(1/\varepsilon)\log\log n}\),
after changing the absolute constants in \(f\).
\end{theorem}
More precisely, for every fixed \(\zeta>0\), one may take
\(f(k)\le k^{(3+\zeta)k}\) for all sufficiently large \(k\).
The same algorithm works for all \(\zeta\); the parameter only
describes the asymptotic upper bound.

\begin{corollary}
Under the assumption
\(\mathrm{NP}\not\subseteq\mathrm{DTIME}(N^{O(\log\log N)})\),
DSA is not APX-hard under standard polynomial-time
approximation-preserving reductions. Here \(N\) denotes the
binary length of the source decision instance.
\end{corollary}
\begin{proof}
A standard gap reduction for APX-hardness from an NP-hard
decision problem would give a constant approximation gap for
DSA on instances of length polynomial in \(N\). Run the scheme
with a fixed accuracy smaller than that gap. Both its polynomial
input-length factor and its factor depending on the number of
requests are bounded by \(N^{O(\log\log N)}\), deciding the
NP-hard problem in that time. In particular, APX-hardness of DSA would contradict the exponential
time hypothesis (ETH).
\end{proof}

\begin{theorem}[Packing small requests]\label{thm:small-main}
Let $L>0$ denote the peak load and $h_{\max}=\max_i h_i$. Put $x=h_{\max}/L$.
A feasible packing of height
\[
 L\bigl(1+O(x^{1/4}\sqrt{\log(2/x)})\bigr)
\]
can be constructed in polynomial bit time in the binary input length, with an absolute constant in the height bound.
\end{theorem}
The proof, given in Section~\ref{weights}, uses only the grouping lemma in
Appendix~\ref{units}; it does not use the dynamic program. Theorem~\ref{thm:main}
and Theorem~\ref{thm:small-main} are the two main results of this paper.

\paragraph{Previous results for DSA.}
Chrobak and \'Slusarek~\cite{cs} established a connection between DSA
and online interval coloring. Kierstead~\cite{kierstead88} proved a First-Fit coloring bound of
$40\omega$, where $\omega$ is the maximum clique size of the interval graph.
Together with the reduction of Chrobak and \'Slusarek this gives
an approximation ratio of 80 for DSA. Kierstead subsequently
gave an algorithm with ratio six~\cite{kierstead}. Gergov
improved the approximation ratio to five~\cite{gergov96}, and then
obtained a packing of height at most \(3L\)~\cite{gergov99}.
Narayanaswamy~\cite{nar} also analyzed a polynomial-time
3-approximation using online interval coloring.
Li, Leong and Quek~\cite{llq} obtained ratios \(4/3\) and \(1.7\)
for integral requests of height at most two and three, respectively.

Buchsbaum, Karloff, Kenyon, Reingold and Thorup~\cite{bk}
gave a polynomial-time \((2+\varepsilon)\)-approximation for the
general problem and polynomial-time approximation schemes for
several special cases. In particular, they constructed packings of
height \(L+O(h_{\max}^{1/7}L^{6/7})\), where
\(h_{\max}=\max_i h_i\). Thus the peak load is a good approximation
to the optimum when all requests are sufficiently small relative to
the peak load. Theorem~\ref{thm:small-main} improves this bound from relative
error $O(x^{1/7})$ (where $x=h_{\max}/L$) to $O(x^{1/4}\sqrt{\log(2/x)})$. We use this principle locally, but a height-dependent charge
allows a wider range of small requests in a cell. In
Section~\ref{weights} we prove a pointwise charged-load estimate
using the grouping algorithm of Appendix~\ref{units}. Unlike
a uniform bound on the maximum height, the charge can be much
smaller for smaller jobs, even when other jobs in the same cell
have substantially larger heights.
Writing $x=h_{\max}/L$, Buchsbaum et al. also proved that there exist
instances for which the relative difference between \(\OPT\) and
\(L\) is at least a constant times \(x^{1/2+\eta}\), for
any fixed \(\eta>0\) and suitable values of \(x\).
We are not aware of a prior published
quasipolynomial-time approximation scheme for unrestricted DSA.

\paragraph{Related packing problems.}
In the storage allocation problem (SAP) on a path, tasks have
profits and one selects a subset that fits below the given capacity
profile. M\"omke and Wiese~\cite{mw15,mw} obtained approximation
algorithms for this objective, including a ratio \(63/32+\varepsilon\)
for uniform capacities and a quasipolynomial-time profit
approximation scheme with resource augmentation~\cite[Theorem 3]{mw}.
The latter allows both a small loss in profit and an increase in
capacity. It does not ensure that all requests are served. For
example, consider \(n\) pairwise disjoint lifetimes, all with
unit profit and height \(H\). Omitting a single request loses only
\(1/n\) of the profit but leaves a request of height \(H\) to be
packed. A profit approximation alone does not bound the peak demand
of the omitted requests by \(O(\varepsilon H)\).
Our time decomposition is related to load-profile techniques for
unsplittable flow on a path (UFP). Bansal, Chakrabarti, Epstein and
Schieber~\cite{bces} initiated the QPTAS line, followed by
Batra et al.~\cite{batra}. Grandoni, M\"omke and Wiese~\cite{gmw21}
used a second separator to halve the number of inherited profile
changes and obtained a running time \(n^{O_\varepsilon(\log\log n)}\).
Our additional weighted median controls a different quantity, the
accumulated variation of the approximation errors across cells. In 2022 Grandoni,
M\"omke and Wiese~\cite{gmw} obtained a PTAS for UFP. However, UFP imposes
only aggregate capacity constraints, not contiguous addresses.
Kar, Khan and Wiese~\cite{kkw} study Round-SAP, where all requests
are packed in the minimum number of copies of a prescribed capacity
profile. Their asymptotic \(2+\varepsilon\) approximation for uniform
capacities and hardness against an APTAS concern the number of copies
and do not resolve DSA, which minimizes the height of a single strip.

For temporary tasks assignment with unrelated machines, Armon,
Azar, Epstein and Regev~\cite{aaer} gave a PTAS for fixed machine
count and a hardness bound of two for unrestricted machine count.
This model uses aggregate machine load rather than contiguous addresses.
For demand strip packing, in which horizontal positions are not fixed,
Jansen, Rau and Tutas~\cite{jrt} proved strong NP-hardness below
\(5/4\) and a pseudo-polynomial-time \((5/4+\varepsilon)\)-approximation.
These distinct models do not imply corresponding hardness results for DSA.

For fixed accuracy the new bound is quasipolynomial, since it is of the
form \(2^{O_\varepsilon(\log n\log\log n)}\), and the bound has
no assumption on the ratio of heights or on the number of simultaneous
requests. Theorem~\ref{thm:main} is an approximation scheme for the
height of a single packing, not for the profit of a subset. Its
running time depends polynomially on the binary input length, rather
than polynomially on the largest input value.

\paragraph{Why some jobs have to be repacked.}
On slots $[0,1)$ and $[1,2)$ put a unit request spanning both slots,
one request of height $b-1$ in the first, and $b-1$ further unit
requests in the second, with integer $b\ge3$. Height $b$ suffices
by keeping the spanning unit at the bottom and reusing all remaining
addresses. Permanently separating the large job from the units needs
$2b-1$. The algorithm must allow an address occupied by a large request at one time
to be used by small requests later. We use reservation windows, namely
consecutive time intervals during which an address cell is reserved for
small requests.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.6cm,y=.55cm,>=Stealth,font=\small]
\begin{scope}
\draw[->] (-.15,0)--(2.35,0) node[right]{time};
\draw[->] (0,-.15)--(0,7.8) node[above]{address};
\filldraw[fill=blue!12,draw=blue!55!black] (0,0) rectangle (2,1);
\node at (1,.5) {$A$};
\filldraw[fill=orange!25,draw=orange!70!black] (0,1) rectangle (1,4);
\node at (.5,2.5) {$B$};
\foreach \j/\name in {1/C,2/D,3/E}{
\filldraw[fill=green!12,draw=green!45!black] (1,\j) rectangle (2,\j+1);
\node at (1.5,\j+.5) {$\name$};}
\draw[dashed] (0,4)--(2.15,4);
\node[left] at (0,4) {$4$};
\foreach \x in {0,1,2}\node[below] at (\x,0) {$\x$};
\node[align=center] at (1,-1.25) {Reuse addresses\\height $4$};
\end{scope}
\begin{scope}[xshift=6cm]
\draw[->] (-.15,0)--(2.35,0) node[right]{time};
\draw[->] (0,-.15)--(0,7.8) node[above]{address};
\filldraw[fill=blue!12,draw=blue!55!black] (0,0) rectangle (2,1);
\node at (1,.5) {$A$};
\foreach \j/\name in {1/C,2/D,3/E}{
\filldraw[fill=green!12,draw=green!45!black] (1,\j) rectangle (2,\j+1);
\node at (1.5,\j+.5) {$\name$};}
\filldraw[fill=orange!25,draw=orange!70!black] (0,4) rectangle (1,7);
\node at (.5,5.5) {$B$};
\draw[dashed] (0,7)--(2.15,7);
\node[left] at (0,7) {$7$};
\foreach \x in {0,1,2}\node[below] at (\x,0) {$\x$};
\node[align=center] at (1,-1.25) {Separate address strips\\height $7$};
\end{scope}
\end{tikzpicture}
\caption{The example with \(b=4\). Job \(A\) has height one and
occupies both time slots. Job \(B\) has height three; jobs \(C,D,E\)
have height one. The left packing reuses the addresses of \(B\);
the right packing permanently separates large and small jobs.}
\label{fig:example}
\end{figure}

\paragraph{Main algorithmic ideas.}
Divide the address space into \(O_a(\log N)\) cells, each a contiguous
address interval. A large request is represented by a rectangle occupying
complete cells, whereas a small request can share a cell with other small
requests. The remaining requests are assigned to a separate address strip,
which we call overflow. Their total demand at each time must be small.
We charge a request of height \(h\) in a cell of width \(W\)
a rational amount \(c(h,W)\ge h\) that depends on the ratio
\(h/W\). The fraction \(h/c(h,W)\) of that request can stay in
its original cell in the comparison packing: its charged load is
exactly \(h\). The remaining fraction goes to overflow.
Averaging over the possible cell sizes bounds the resulting loss. At a time separator the algorithm must describe
when each cell is reserved and how much of its capacity is needed.
A monotone load on one side of the separator has $O_a(\Lambda)$
rounded levels. Even with a polynomial in $\log N$ possible time
coordinates, specifying each level change separately costs
$O_a(\Lambda^2)$ bits per cell.

For small loads we select coordinates from a shorter ordered list.
If $k$ changes use $r$ possible positions, the positions in order
can be specified in $\lceil\log_2\binom{r+k-1}{k}\rceil$ bits.
For example, the repeated positions $2,2,5$ become the subset
$\{3,4,8\}$ after adding their ranks. This takes only $O(r+k)$
bits. Two difficulties remain. A short list can introduce excessive
error in one cell, and changes can accumulate over many ancestors.
We refine the time partition only in cells that need it and control
the accumulated error by a weighted median. A second median gives
more weight to older changes, limiting how many of them survive.

The algorithm first enumerates a trial height and a discretization of the
address space. For each such choice it solves a dynamic program that
recursively splits the time horizon. It then rounds the fractional
assignments and constructs contiguous placements for the remaining requests.
The decisive property is that a group of requests containing the same
time separator has a monotone load on either side of the separator.

Section~\ref{sec:alg} describes the algorithm in execution order.
Sections~\ref{sec:structure} and~\ref{sec:profiles} prove that a
feasible comparison packing leads to an accepted search.
Section~\ref{sec:encoding} counts states and transitions.
Section~\ref{sec:round} proves the rounding and height bounds.
Section~\ref{sec:time} collects the bit costs. There are three separate
proof obligations. First, for every feasible trial height there must be
at least one accepted dynamic-programming tree (completeness). Second,
\emph{every} accepted tree, even if its trial height is below the optimum,
must yield a packing within the stated bound for that trial (soundness).
Third, both the search and reconstruction must obey the bit-time bound.
The comparison packing and both weighted medians are used for the first
obligation; the geometric checks, local LPs and deterministic rounding
are used for the second. The encoding is needed for the third.

\section{The algorithm}\label{sec:alg}
We first give the search rules. The reader need not infer optimal
addresses from the following discretizations: the unknown optimal packing
will be used only in the completeness proof. The search itself consists
entirely of finite enumeration, linear programming and the recursion
described below. All choices described as guesses are
enumerated deterministically. Random row levels are used only to prove
existence of a successful grid; randomized destinations are used only
to derive the estimator for deterministic rounding. A \emph{comparison packing} is a feasible
packing at a trial height, used only to prove that some choices succeed.
A job means a request. For the empty input return the empty packing.

\paragraph{Overview of the four steps.}
For a reader following the algorithm for the first time, it is useful
to distinguish four intermediate solutions.
\begin{enumerate}
\item Starting from a trial height \(H\), construct a finite family
of address grids. In one such grid, every job in a feasible comparison
packing is either placed in a rectangle, assigned to a cell, or moved
to overflow. Each cell has a feasible load, but the addresses of its
small jobs will no longer be fixed.
\item Find a description of such an assignment by dynamic programming.
At a node, only jobs covering its pivot are dealt with; the remaining
jobs belong to one of the two children. To avoid remembering the
individual small jobs of earlier nodes, store rounded upper bounds on
their load. Solve a linear program (LP) to assign the current jobs
fractionally. For soundness it is enough that these upper bounds
fit in the capacity budgets.
\item Convert the fractional assignments into integral assignments.
Some jobs may have to be moved from their tentative cells to overflow
to enforce a load bound at every time. Show that their combined load,
over all cells, is small. This step does not yet allocate addresses
inside each cell.
\item Use the small-request algorithm to allocate actual contiguous
addresses within every cell and in the overflow strip. Enlarge the
address grid just once, and append the overflow strip.
\end{enumerate}
The first step is analyzed in Section~\ref{sec:structure}, the second
in Sections~\ref{sec:profiles} and~\ref{sec:encoding}, and the last
two in Section~\ref{sec:round}.

\subsection{Accuracy parameters and height-dependent charges}
We reserve a fraction $\eta$ for the loss due to an unsuitable choice of scale
and $48a$ for all other losses. The latter is smaller by a
logarithmic factor as $\varepsilon$ tends to zero. The final estimate uses
at most $24a$ in addition to $\eta$; we retain $48a$ of slack to keep
the intermediate inequalities simple, without changing the leading running-time bound.
Use the following accuracy parameters
\[
 a=1/\lceil128\lceil\log_2(2/\varepsilon)\rceil/\varepsilon\rceil,
 \quad D=\max\{2,\lceil1/(\varepsilon-48a)\rceil\},
 \quad \eta=1/D .
\]
Set $S=1/a$, an integer. To check that these expressions are well defined, note that
$a\le\varepsilon/128$, so $\varepsilon-48a\ge5\varepsilon/8>0$.
As $D\ge1/(\varepsilon-48a)$, we have $\eta\le\varepsilon-48a$;
$D\ge2$ gives $\eta\le1/2$. Furthermore,
$a=\Theta(\varepsilon/\log(2/\varepsilon))$ implies
$D=(1+o(1))/\varepsilon$ as $\varepsilon\to0$.
Put
\[
 p=2^{\lceil\log_2(1024/a)\rceil},\quad
 \ell_p=\log_2(2p),\quad
 \lambda_0=1/(2^{60}p^2 \ell_p^2),\quad
 \beta=\lambda_0/(2^{18}\ell_p)^2.
\]
For a cell of width $W$ let $V=\lambda_0 W$.
For $v\le\beta W$ let $s(v,W)$ be the largest power of two
at most both $p$ and $\sqrt{V/v}$. Charge this request
\[
           c(v,W)=(1+32/s(v,W))v
\]
in this cell. To compute $s(v,W)$, try the powers of two up to $p$, retaining
those with $s^2 v\le V$. In particular, no square root need be computed.
The eligibility condition $v\le\beta W$ implies
$\sqrt{V/v}\ge2^{18}\ell_p$, so the largest eligible power of two
is at least $\min(p,2^{17}\ell_p)\ge32$. Thus the charge is rational
and lies between $v$ and $2v$. Since $p=\Theta(1/a)$ and
$\ell_p=\Theta(\log(2/a))$, substituting into the definitions gives
$1/\beta=2^{96}p^2\ell_p^4=O(a^{-2}\log^4(2/a))$. The upper
bound $c(v,W)\le2v$ is needed for rounding; the more precise
formula makes the loss from scale selection smaller.

\paragraph{Example of the accounting.}
Write $s=s(v,W)$ and measure height in units of $v$.
The two columns below give the contributions to the two load constraints.
\begin{center}
\begin{tabular}{lcc}
\hline
Assignment & Ordinary cell & Overflow \\
\hline
Entire request in the cell & $1+32/s$ & $0$ \\
Entire request in overflow & $0$ & $1$ \\
Fraction $s/(s+32)$ in the cell & $1$ & $32/(s+32)$ \\
\hline
\end{tabular}
\end{center}
The last row explains the comparison used in the proof. Only the
first two rows are possible after rounding.

\subsection{Trial height and address grid}
Sort the distinct endpoints \(t_1<\cdots<t_{q_0}\) of all
lifetimes; the elementary slots are the intervals
\([t_j,t_{j+1})\), \(1\le j<q_0\). Since \(q_0\le2n\), there are
at most \(2n-1\) slots. A request occupies exactly a consecutive
set of slots; from now on we identify \(I_i\) with this set and
write \(l_i,r_i\) for its first and last occupied slot. This
identification preserves all overlaps, including the case of equal
endpoints, since the original lifetimes are half-open.
Compute \(L\) by a sweep through the endpoints, processing ends
first at ties. Try candidate heights $H=L(1+a)^i$ for $i=0,1,\ldots$ in increasing order through the first value
at least $nL$. For each trial the procedure either rejects it, in which case
\(H<\OPT\), or constructs a packing of height at most
\((1+a)(1+\eta+9a)(1+4a)H\). A successful trial need not certify that
\(H\) itself is feasible. We will prove these two statements separately. Write
\[
 T=(1+4a)H,\quad Q=\lceil\log_2(2+n)\rceil,\quad
 m=\lceil\max\{32(\eta+a)Q/a^2,p^2/\lambda_0,1/\beta\}\rceil,\quad R=T/m.
\]
Divide $[0,T)$ into $m$ consecutive address rows of width $R$. The width of a row or cell
means its extent in the address dimension.
The cell width at level $j$ will be $w_j$. Define
\[
 P=\lceil2/a^2\rceil,\quad
 B=\lceil 2/(a\beta)\rceil,\qquad
 w_1=R/P,\quad w_j=w_1 B^{1-j}\quad(1\le j\le D).
\]
A row chooses one level $j$ and is divided into cells of width $w_j$.
Every cell boundary of a coarser level is a boundary of all finer levels
in that row.

The number of cells in a row of level \(j\) is \(PB^{j-1}\),
an integer. Thus a possible placement of a large rectangle on the
coarsest grid is compatible with every later choice of row levels.
The separation factor \(B\) will ensure that a job is neither
small nor large in at most one level of a row. The number of cells satisfies
\begin{equation}\label{eq:cells}
 F\le m P B^{D-1}=O_a(Q).                                      
\end{equation}
All grids start at the bottom of their row, and row boundaries are multiples of $w_1$.

A request of height \(h\ge aR\) must be placed explicitly, meaning
that its reserved bottom address and rounded height are fixed by the
algorithm rather than determined by an LP. It can use a rectangle contained in $[0,T)$ in the address dimension,
whose bottom and top are on the $w_1$-grid and whose height is
$w_1\lceil h/w_1\rceil$. Here and below a rectangle has the original
lifetime of the request and a reserved address interval. The extra
height, if any, is reserved but need not be used by the request. All remaining requests have $h<aR$ and may be
sent to a separate overflow set. Every such request not sent to overflow chooses one row.
For a row of level $j$ it has the following two choices when eligible.
\begin{itemize}
\item If $h\ge w_j/a$, it can be explicit in a rectangle contained in that
row, with both endpoints on the $w_j$-grid and height $w_j\lceil h/w_j\rceil$.
\item If $h\le\beta w_j$, it can be assigned as a small request to a cell of
that row whose entire address range is free of explicit rectangles throughout
the request's lifetime. Small requests share a cell subject to its load budget.
\end{itemize}
Thus every explicit rectangle is a union of complete cells. Figure~\ref{fig:grid} illustrates the address structure.

In particular, for a job of height less than \(aR\), the medium
range \(\beta w_j<h<w_j/a\) of a row is deliberately not allowed
in that row. Such a job may instead use another eligible row,
or be assigned to overflow. The inequalities include the two threshold
equalities in the small and explicit cases. All jobs assigned to
overflow have height strictly less than \(aR\); this bound will be
essential for the final repacking.
For an ordinary cell $b$ write $W_b$ for its width. For each eligible ordinary destination set $c_{ib}=c(h_i,W_b)$;
for overflow set $c_{i0}=h_i$. All load profiles and LP capacity
constraints count these charges, not the uncharged heights.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.13cm,y=.61cm,font=\small,>=Stealth]
\fill[orange!13] (0,9) rectangle (9,10.15);
\node at (4.5,9.58) {Overflow strip (appended after dilation)};
\foreach \y in {0,3,6,9} {\draw[thick] (0,\y)--(9,\y);}
\foreach \y in {1,2,4,5,7,8} {\draw[gray!65] (0,\y)--(9,\y);}
\foreach \y in {3.5,4.5,5.5} {\draw[gray!65,densely dotted] (0,\y)--(9,\y);}
\draw[thick] (0,0)--(0,10.15)--(9,10.15)--(9,0);
\foreach \y/\txt in {1.5/{row 1},4.5/{row 2},7.5/{row 3}}{\node[left] at (0,\y){\txt};}
\filldraw[fill=blue!25,draw=blue!60!black] (1,2) rectangle (3.4,4);
\node[align=center] at (2.2,3) {mandatory\\explicit};
\filldraw[fill=orange!25,draw=orange!65!black] (1,0) rectangle (3.9,1);
\node[align=center] at (2.45,.5) {row-specific explicit};
\filldraw[fill=green!18,draw=green!45!black,dashed,thick] (5,4) rectangle (8.5,4.5);
\draw[green!45!black,->] (6.7,6.6) node[above,align=center]{reservation window\\in a fine cell}--(6.7,4.5);
\draw[<->] (9.25,7)--(9.25,8) node[midway,right]{$w_1$};
\draw[<->] (9.25,5.5)--(9.25,6) node[midway,right]{$w_j$};
\draw[<->] (-.95,0)--(-.95,3) node[midway,left]{$R$};
\draw[->] (0,-.35)--(9.4,-.35) node[right]{time};
\end{tikzpicture}
\caption{Schematic grid (not to scale). Rows 1 and 3 use a coarse level;
row 2 has a finer level. A mandatory explicit rectangle may cross row
boundaries. A row-specific explicit rectangle stays within one row.
The dashed window is reserved for small requests and cannot overlap an
explicit rectangle using its cell.}
\label{fig:grid}
\end{figure}

\subsection{Time ranges and states}
Enumerate the $D^m$ row choices separately. Fix one of them.
Use $b=1,\ldots,F$ to index ordinary cells of widths $W_b$ and
write $W_0=T$ for the scale used to measure overflow. Thus
the \(F+1\) actual destinations have total scale \(2T\).
For counting let \(M=mPB^{D-1}+1\), an upper bound on their number. 
Set
\[
 F_{\max}=mPB^{D-1},\quad h_*=\min(aR,w_D/a),\]
\[
 d=3\lceil\log_2(2n+1)\rceil+3,\quad
 \ell=1+\lceil\log_2(d+1)\rceil .
\]
Begin with the entire time range. We build a binary recursion tree.
At a node \(v\) with nonempty range \(J=[l,r]\) of slot indices,
choose a pivot (time separator) \(t_v\in J\) and remove that slot.
The left child, if nonempty, has range \([l,t_v-1]\); the right
child, if nonempty, has range \([t_v+1,r]\).
The group \(G_v\) of jobs assigned to node \(v\) consists of the jobs contained in \(J\) and
covering $t_v$. These are precisely the jobs first encountered at this
pivot. A job removed earlier covers a pivot outside $J$, and a job
still unassigned after this split lies wholly in one child.

To justify this formally, suppose a request is wholly contained in
the range of a node. Either it covers its pivot and enters \(G_v\),
or it avoids the pivot. In the latter case its lifetime is consecutive,
so it is contained entirely in one child. By induction from the root,
every job is assigned at exactly one node; no job contained in a
child has already been assigned to an ancestor. In particular
the groups \(G_v\) form a partition of the input jobs. At a fixed
slot, only groups on the unique root-to-slot path can contain active
jobs.

At depths $0,3,6,\ldots$ take the middle slot, breaking ties to the
left. At the intervening depths try the middle slot and every slot
in $J$ on the lists already computed at strict ancestors. A middle split reduces the number of slots in either child to
at most half the parent length. Every three consecutive depths
contain a middle split, and initially there are at most \(2n-1\)
slots. After \(\lceil\log_2(2n+1)\rceil\) middle splits the range
would have length less than one. Hence the number of nodes on any
root-to-leaf path is bounded by the stated \(d\). The other two
depths allow two weighted medians in the proof. A weighted median
means a slot such that the total weight strictly to either side
is at most half the total weight. The algorithm enumerates possible
pivots without knowing the weights in the comparison packing. The two
median steps are separate because a single pivot need not halve two
different distributions of weight simultaneously.

Use a dynamic programming table indexed by the inherited data.
An explicit ancestor rectangle that meets the current time range covers its first
or last slot, since it also covers an ancestor separator outside the range.
There are at most $2T/h_*$ such rectangles. Their identities and placements
determine all inherited explicit obstructions. For each cell the union of
inherited reservation windows, clipped to the range, is a prefix and a suffix,
either of which may be empty. Keep only those two intervals. Sum the inherited
load profiles separately for ancestors with their pivots to the left
and to the right. Within the range the first sum is nonincreasing and the
second nondecreasing. These two sums describe all inherited upper load bounds. Indeed, a reservation
window contains the pivot of its source node, which lies outside
the current range. Its intersection with the current range is thus
empty or a prefix or suffix. Taking the longest prefix and suffix
preserves the union exactly. The same reasoning shows that an
ancestor group with pivot to the left can only lose jobs as time
advances inside the current range, and one with pivot to the right
can only gain jobs. No individual ancestor job assigned fractionally
needs to be stored.

Store the two directional sums by their first values and their
interior changes. An interior change at $t$ means a difference
between consecutive slots $t-1,t$ of the range. The sign of a change
is determined by whether its source pivot lies to the left or to the
right of the range. In each direction a first value and every
subsequent change determine the value at any slot by addition.
Store the pivot path and the choice of child at each step as well.
The root range is known, so that this path determines the current
range and all the lists of available coordinates.

\paragraph{Interpretation of a table entry.}
Fix \(H\) and the row levels. A table entry for a range \(J\)
is the tuple
\[
\sigma=\bigl(J,\pi,\mathcal X,
(\mathcal W_b^-,\mathcal W_b^+)_{b=1}^{F},
(f_b^-,f_b^+)_{b=0}^{F}\bigr).
\]
Here $J$ is the current range and $\pi$ consists of the ordered ancestor pivots and the choices of left
or right child. In addition, the other three components contain (i) the identities and positions of the inherited
explicit rectangles meeting \(J\), (ii) two clipped reservation
intervals (prefix and suffix, possibly empty) for each ordinary
cell, and (iii) the two directional inherited profiles for each of the
actual destinations. For (iii), the representation also retains the
source of each interior change, as specified in
Section~\ref{sec:encoding}. Here $\mathcal X$ denotes the set of rectangles, $\mathcal W_b^-$ and
$\mathcal W_b^+$ the prefix and suffix windows, and $f_b^-,f_b^+$
the directional sums, respectively. These are the data needed by every future
transition. The entry is true if the algorithm can place or
fractionally assign all jobs contained in \(J\) while respecting the
inherited restrictions and the representation bounds. Its value
does not depend on the precise fractions chosen by earlier LPs,
because the stored profiles are upper bounds for those fractions.
A formal justification is given in Lemma~\ref{lem:state-sufficiency}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.95cm,y=.62cm,font=\small,>=Stealth]
\foreach \x in {0,...,9}{\draw[gray!45] (\x,0)--(\x,4.5);}
\fill[orange!15] (4,0) rectangle (5,4.5);
\draw[dashed] (4,0)--(4,4.5);
\foreach \x in {1,...,9}{\node[below] at (\x-.5,0){\x};}
\foreach \l/\r/\y/\nm in {0/6/3.9/A,2/8/3.15/B,4/9/2.4/C}{
\filldraw[fill=blue!12,draw=blue!60!black] (\l,\y-.23) rectangle (\r,\y+.23);
\node at ({(\l+\r)/2},\y){\nm};}
\filldraw[fill=green!18,draw=green!45!black] (0,1.3) rectangle (3,1.76);
\node at (1.5,1.53){$D$};
\filldraw[fill=green!18,draw=green!45!black] (6,.4) rectangle (9,.86);
\node at (7.5,.63){$E$};
\draw[->] (4.5,5.15) node[above]{pivot 5}--(4.5,4.5);
\draw[<->] (0,-.75)--(4,-.75) node[midway,below]{left child};
\draw[<->] (5,-.75)--(9,-.75) node[midway,below]{right child};
\end{tikzpicture}
\caption{A time split. Jobs \(A,B,C\) cover pivot 5 and are assigned
at the current node. Jobs \(D\) and \(E\) are handled in the left and
right children, respectively. Within either child, every surviving job
from the current node enters from one boundary of the child.}
\label{fig:split}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.05cm,y=.73cm,>=Stealth,font=\small]
\foreach \y/\p/\lab in {4/4/{middle slot},2/2.5/{median of error variation},0/5.5/{median of weighted changes}}{
  \draw[thick] (0,\y)--(8,\y);
  \foreach \x in {0,...,8}{\draw[gray] (\x,\y-.12)--(\x,\y+.12);}
  \draw[red!75!black,very thick] (\p,\y-.35)--(\p,\y+.38);
  \node[anchor=west] at (8.18,\y){\lab};
}
\foreach \x/\h in {1/.25,2/.6,2.5/.8,5/.3,7/.4}
  \fill[blue!50] (\x-.11,2.15) rectangle (\x+.11,2.15+\h);
\foreach \x/\h in {1/.2,3/.45,5/.4,5.5/.9,6/.25,7/.25}
  \fill[green!55!black] (\x-.11,.15) rectangle (\x+.11,.15+\h);
\node[anchor=east] at (-.2,4){Step 1};
\node[anchor=east] at (-.2,2){Step 2};
\node[anchor=east] at (-.2,0){Step 3};
\end{tikzpicture}
\caption{The three pivot rules, shown schematically on separate ranges.
The first splits the number of slots. Bar heights in the second
represent weighted variations of approximation errors, and in the
third they represent the weights of inherited changes. The median
of each weighted list discards at least half the old mass from
each child. These are different quantities, controlled on separate
steps of the cycle.}
\label{fig:three}
\end{figure}

\subsection{Coordinates and values for a local choice}
The following lists are public, meaning that the algorithm can
compute them from the input, the fixed grid and the pivot path.
In particular $T/\min_b W_b\le F_{\max}$ and
$F_{\max}/m=PB^{D-1}$, with $F_{\max}<M$.
Put $w_{\min}=w_D$ and $\theta=aw_{\min}/(64d)$. We use these coordinate lists to restrict the positions that can occur in a table entry.
At node $v$ write $G_v$ for its entire group and define
\[
        g_v(t)=\sum_{i\in G_v:\ t\in I_i}h_i .
\]
Thus $0\le g_v(t)\le L\le H$. On the slots up to the pivot \(t_v\) this function is
nondecreasing: a job in \(G_v\) can start but cannot end
before \(t_v\). From \(t_v\) onwards it is nonincreasing: no
job in \(G_v\) can start after \(t_v\). For example, the
three jobs \(A,B,C\) of Figure~\ref{fig:split}, with unit heights,
have profile \((1,1,2,2,3,3,2,2,1)\).
On each of these two sides partition the slots into maximal nonempty
consecutive blocks of constant $\lfloor g_v(t)/\theta\rfloor$,
and split off $t_v$ as a singleton block. Put the first and last slot
of every block in the precomputed set of endpoints $E_v$. Each side has at most
$2+\lfloor H/\theta\rfloor$ blocks, even when many jobs have an endpoint
at the same time. For any subset of the group, its demand differs by
less than $\theta$ between any two slots of one block. More explicitly,
if $s<t$ are on the increasing side of the pivot, the set of jobs
active at $s$ is contained in the set active at $t$. Hence the difference
in demand of any subset is nonnegative and at most $g_v(t)-g_v(s)<\theta$.
On the decreasing side the containment is reversed. The same reasoning
applies to a fractional subset with each job contributing a fixed
amount between zero and its height; we will apply it to the comparison
assignment, not to an arbitrary LP solution with charged heights.

Call these the fine blocks. Include the neighbors of listed slots
when they exist, so that either end of a change can be described.
For windows use the original block endpoints.
\paragraph{A second family of time partitions.}
Use integer precision indices \(0\le i\le\ell\). Set
\(c_0=a/128\), \(u_i=c_0 2^{-4i}\), and \(b_i=4c_0 2^{-i}\).
The parameter \(u_i\) determines the fineness of the partition, and
\(b_i\) will be its error allowance.
At a node $v$ and on either side of its pivot, group slots by the
integer
\[
 \left\lfloor\log_{1+u_i}
        \left(1+\frac{d g_v(t)}{H}\right)\right\rfloor .
\]
Separate the pivot as a singleton. The resulting consecutive blocks are determined by the input
and the pivot, not by a packing. To see the bound on their number,
the argument of the logarithm lies between \(1\) and \(1+d\).
Since \(\ln(1+u_i)\ge u_i/2\), there are at most
\(2+2\ln(1+d)/u_i=O_a(2^{4i}\ell)\) distinct blocks on either
side, including the singleton pivot. Here and below \(\ln\) denotes
the natural logarithm. If \(A\) is such a block, all its values of
\(1+d g_v/H\) lie in an interval \([(1+u_i)^j,(1+u_i)^{j+1})\)
for some integer \(j\). Writing \(g_{\min},g_{\max}\) for the
minimum and maximum of \(g_v\) on \(A\), we obtain, for \(t\in A\),
\[
 g_{\max}-g_{\min}
 \le u_i(g_{\min}+H/d)
 \le u_i(g_v(t)+H/d).
\]
This is the error estimate we will use for this partition.
All blocks can be found using rational comparisons with the powers. Include the ends of these blocks and their valid
neighbors in the public coordinate lists for pivot coding. Their union over all
indices and a path still has size $d^{O_a(1)}$, so a coordinate
costs $O_a(\ell)$ bits. Starting with the root range, an earlier pivot
is decoded from a middle-slot symbol or an index in the union so far.
Its group and coordinate lists can then be computed, and a child bit specifies
the next range. The whole path costs $O_a(d\ell)$ bits.

The point of the two partitions is different: the fine partition
uses absolute error \(\theta\); the partition of index \(i\)
uses a relative bound and has far fewer blocks when \(i\) is small.
The analysis will choose a separate index for each destination.
The algorithm tries choices of indices and profiles within the
representation bounds; it does not calculate the true approximation
error.

For a destination of scale \(W\), we additionally discretize the
values of the load, rather than the time coordinates. Use a grid of
load values consisting of zero and the distinct numbers at most
\(2W\) of the form
\[
 \tau_W\lceil q^j\rceil,\qquad
 \tau_W=\frac{aW}{64d},\quad q=1+\frac a{64},\quad j=0,1,\ldots .
\]
A load profile is a function of the slots, and an upper load
profile represents the capacity reserved for one group in one
destination. The grid consists of integer multiples of \(\tau_W\).
In Section~\ref{sec:adaptive-median} we show that rounding a
load at most \(W\) upwards to this grid incurs only a relative
error \(q-1\) and an additive error \(2\tau_W\). The grid of
load values is independent of the two time partitions.

\begin{center}
\small
\begin{tabular}{@{}lp{.72\linewidth}@{}}
\toprule
Parameter & Meaning\\
\midrule
$k,S,a,\eta$ & $k=1/\varepsilon$, $S=1/a$; $a$ budgets small losses, $\eta=1/D$ budgets unsuitable levels.\\
$D,H,T,Q$ & Number of levels, trial height, stretched height, logarithmic size bound.\\
$m,R,P,B$ & Number and width of rows, coarsest cells per row, refinement factor.\\
$w_j,W_b,F$ & Width at level $j$, width of destination $b$, number of ordinary cells.\\
$F_{\max},M$ & Upper bounds on number of cells and destinations, respectively.\\
$p,\ell_p,\lambda_0,\beta$ & Charge and box parameters; $\beta$ is the relative small-request cutoff.\\
$d,\ell,\theta$ & Depth bound, maximum precision index, fine-block tolerance.\\
$u_i,b_i$ & Relative partition precision and error allowance of index $i$.\\
$\tau_W,q$ & Unit of profile values and geometric rounding ratio.\\
\bottomrule
\end{tabular}
\end{center}

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{.17\linewidth}p{.25\linewidth}p{.25\linewidth}p{.22\linewidth}@{}}
\toprule
\raggedright Object & \raggedright Discretization & \raggedright Error bound & \raggedright Use \tabularnewline
\midrule
\raggedright Time (fine) & \raggedright Equal $\lfloor g_v/\theta\rfloor$; $O(H/\theta+1)$ blocks per side & \raggedright Absolute variation $<\theta$ & \raggedright Windows; high profile levels \tabularnewline
\raggedright Time (precision $i$) & \raggedright Equal logarithmic index; $O_a(2^{4i}\ell)$ blocks per side & \raggedright $u_i(g_v(t)+H/d)$ & \raggedright Low profile levels \tabularnewline
\raggedright Load values & \raggedright Geometric grid in units of $\tau_W$; $O_a(\ell)$ levels & \raggedright Rounded bound $qy+2\tau_W$ & \raggedright All stored profiles \tabularnewline
\bottomrule
\end{tabular}
\caption{The three discretizations. The two time partitions determine possible change coordinates; the load grid determines possible values.}
\label{tab:discretizations}
\end{table}

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lp{.29\linewidth}p{.43\linewidth}@{}}
\toprule
Depth mod 3 & \raggedright Pivot rule & \raggedright Purpose \tabularnewline
\midrule
0 & \raggedright Middle slot & \raggedright Halve the number of slots. \tabularnewline
1 & \raggedright Median of weighted error variation & \raggedright Halve inherited error variation; bound the number of destinations requiring larger precision indices (Lemma~\ref{lem:accuracy}). \tabularnewline
2 & \raggedright Median of aged record weights & \raggedright Halve inherited record weight; bound the number of table entries (Section~\ref{sec:encoding}). \tabularnewline
\bottomrule
\end{tabular}
\caption{The three pivot rules. At depths 1 and 2, the algorithm enumerates candidate slots; the median is used in the completeness proof only.}
\label{tab:pivots}
\end{table}

\begin{center}
\small
\begin{tabular}{@{}lp{.69\linewidth}@{}}
\toprule
Parameter choice & Main inequality explaining the choice \\
\midrule
$a,D,\eta$ & $\eta+48a\le\varepsilon$; $\varepsilon/a=O(\ell_p)$ in Lemma~\ref{lem:structure}.\\
$p,\lambda_0$ & $32/p\le a/32$; $2^{40}\lambda_0 Wp\ell_p^2\le aW/2$ in Lemma~\ref{weighted}.\\
$\beta,B$ & $\sqrt{\lambda_0/\beta}=2^{18}\ell_p$; $w_{j+1}/a<\beta w_j$.\\
$P,m$ & $2w_1\le a^2R$; $ma^2/(8(\eta+a))\ge4Q$ and overflow eligibility.\\
$d,\ell$ & One middle split per cycle; $d<2^\ell$ ensures an admissible precision.\\
$\theta,u_i,b_i$ & $2dF\theta\le aT/32$; $u_i\le b_i/2$ and $\sum_i b_i\le a/16$.\\
$\tau_W,q$ & $2d\tau_W=aW/32$ and $q-1=a/64$.\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{How to enumerate a profile.}
Regard the distinct grid values as levels numbered from zero.
Store the pivot level and describe the changes on both sides
while moving towards the pivot. A jump from level $l$ to level
$r$ crosses the indices $l+1,\ldots,r$. A record specifies a
coordinate and one index or a consecutive run of indices at it.
The coordinate is always the later slot in chronological order.
An ordinary record uses one index and a boundary from a partition
of precision $i$. An exceptional record may use a fine boundary
and several indices. For each cell guess the precision and a
division between low and high levels given by rounding $u_iW$
upwards. Ordinary records are used only for low levels. Charge
$1+i$ per ordinary record and $\ell$ per exceptional record.
Enumerate these lists by the subset procedure of
Section~\ref{sec:encoding}, which gives the exact limits on
their weights. Recover the function by subtracting the specified
grid increments from the pivot value as one moves outwards.
Reject any list inconsistent with its crossing indices.
The search never needs to know the true load of a comparison
packing.

\subsection{A transition and its feasibility test}
At each node $v$ with pivot $t_v$ the search enumerates the following
data.
\begin{enumerate}
\item Choose the explicit requests among those assigned to $v$ and enumerate
their allowed rectangles. To enumerate them, first form the input list of all jobs of height
at least $h_*$ covering the pivot (see Section~\ref{sec:encoding});
only subsets of this list are needed. There are at most $T/h_*$
chosen explicit jobs, where
$h_*=\min(aR,w_D/a)$, since they all cover $t_v$ and their rectangles must
be disjoint there. This bound is $O_a(F_{\max})$, where
$F_{\max}=mPB^{D-1}$. All mandatory explicit requests are included. Check
all new explicit rectangles against one another and against explicit rectangles
chosen at ancestors.
\item For each ordinary cell $b$, guess either no window or a consecutive
range of slots $\mathcal W_{vb}$ in the node's range that contains $t_v$. Both endpoints must belong to $E_v$. When a window
is named, it reserves the entire cell against explicit rectangles throughout
the window. Check every new window against all explicit rectangles already
chosen, including at this node. Check every new explicit rectangle against all
windows already chosen, including those at ancestors. The node's windows and
explicit rectangles are passed down to both children.
\item For every cell $b$ of width $w$ guess an upper load profile
$f_{vb}$ for the node's own small jobs assigned there. It vanishes outside
the node range, is nondecreasing through $t_v$ and nonincreasing thereafter.

For overflow use the same rule with $W=T$. Values must belong to
the grid above. Enumerate the lists just described and enforce
\begin{equation}\label{eq:capacities}
 \sum_{v\text{ on the current path}} f_{vb}(t)\le(1+a)w,
 \qquad
 \sum_{v\text{ on the current path}} f_{v0}(t)\le(\eta+4a)T                  
\end{equation}
for all slots of the current node. Profiles have finite support, and checking
ancestors suffices since jobs in disjoint child ranges never interact.
\end{enumerate}

For the remaining jobs assigned to \(v\), solve one linear feasibility program.
For a job $i$, introduce $x_{ib}\ge0$ only for its eligible destinations.
An ordinary destination requires $h_i<aR$, $h_i\le\beta W_b$ and
$I_i\subseteq \mathcal W_{vb}$, identifying $I_i$ with its occupied slots. Destination $0$
requires $h_i<aR$. Impose
\begin{equation}\label{eq:lp}
 \sum_b x_{ib}=1,\qquad
 \sum_{i\text{ assigned to }v:\,t\in I_i} c_{ib} x_{ib}
       \le f_{vb}(t)\quad\text{for all destinations and slots}.       
\end{equation}
The first constraint assigns each nonexplicit job completely; the
second bounds the fractionally assigned load by the reserved profile
at every slot and in every destination. We permit fractional assignments
because an integral rounding at each node separately would have to control
all the later overflow simultaneously. Section~\ref{sec:round} rounds all
accepted local LP solutions together, bounding overflow globally at every slot.
Only nonexplicit jobs occur
in \eqref{eq:lp}. Disallowed entries are zero. A local choice is feasible if all the geometric and capacity checks
pass and its LP is feasible. It is an accepting transition if both
children also have true table entries with the resulting inherited
data. Solve the children recursively and store the first accepting
transition. Conversely, if every local choice fails these conditions,
the table entry is false. Note that the variables \(x_{ib}\) are
local to the node at which job \(i\) is considered: we do not
have independent variables for the same job in two subproblems.
The two children have disjoint time ranges, and the same bounds
on ancestor jobs are passed to both.

\begin{lemma}[Sufficiency of a table entry]\label{lem:state-sufficiency}
For a fixed trial height and fixed row levels, two partial searches satisfying all earlier transition tests that
induce the same table entry on a range $J$ have exactly the same admissible
continuations within $J$.
\end{lemma}
\begin{proof}
The entry fixes the pivot path. A job contained in $J$ cannot
cover an earlier pivot (none lies in $J$), and a job not contained
in $J$ either is already assigned or lies outside the range.
More specifically, if it meets $J$ but is not contained in $J$,
then at the first split that its lifetime crosses it covers the
removed pivot. Thus the jobs still to be assigned within $J$
are precisely the jobs contained in $J$. All coordinate lists
of ancestors can be reconstructed from their known ranges and pivots.
Every inherited explicit rectangle meeting $J$ is recorded. Those that do
not meet $J$ cannot conflict with a future rectangle or window in $J$.
The clipped reservation intervals preserve the entire union of reservations
inside $J$; the future geometric tests therefore have identical outcomes.
For the load checks, add the two directional inherited profiles to every
new local profile. Their values are recovered by summing the stored
first values and the signed changes at or before the slot being tested.
No actual fraction of an ancestor is used in the test:
its local LP has already guaranteed that its contribution is no greater
than the stored profile throughout its lifetime. Consequently the capacity
tests and all local LPs coincide for both partial searches. Finally the
record sources, ages and initial values, together with the path, determine
exactly the same lists after restriction to each child. Thus the same
representation bounds are tested. For the empty range the assertion is
immediate. For a nonempty range, the arguments above give identical allowed
local choices and identical child entries; induction on the number of slots
shows that both partial searches admit precisely the same continuations.
The children can be combined because their ranges are disjoint.
\end{proof}

\paragraph{Example of a transition.}
Consider a range consisting of slots 1, 2 and 3, with pivot 2. Suppose
a cell of width \(W\) is reserved on all three slots and there are two
nonexplicit jobs of height \(h\le\beta W/2\), occupying slots
\(\{1,2\}\) and \(\{2,3\}\), respectively. Assigning both completely to
this cell yields the charged load sequence \((c(h,W),2c(h,W),c(h,W))\). A valid local profile
is obtained by rounding these values upwards to the load grid. For
example, if both rounded values are distinct, the left child receives
the first value and the right child the last value; the two changes at
the pivot no longer lie in either child. The children must still respect
the respective inherited loads and the reserved window. If the rounded
profile and the previously reserved load together exceed the cell capacity
in \eqref{eq:capacities}, this choice is rejected, even though its local assignment satisfies
\eqref{eq:lp}. This illustrates why both the program and the inherited capacity
check are needed.

To form a child state, clip rectangles and windows to the new range,
take the union of reservations for each cell and add the current
profiles to the appropriate directional sums. Evaluate the new first
values before discarding changes outside the child. Keep only changes
interior to the child, retaining their source and increasing their age.
For example, suppose a decreasing inherited profile on slots $1$ to $6$
has values $(8,8,6,6,3,3)$ in units of $\tau_W$.
Its first value is $8$, and its changes are $-2$ at slot $3$ and
$-3$ at slot $5$. If the new pivot is $2$, the right child is
$[3,6]$. It receives first value $6$ and only the change $-3$
at slot $5$. In the left child $[1,1]$ there is no interior change.
In particular one must evaluate the child's first value before dropping
the change at its first slot. The same operation applies to the sum
of several profiles. The age counts
the splits since the source pivot. A record of age $j$ has its
initial weight multiplied by $(6/5)^j$. Discard an over-budget
child as specified in Section~\ref{sec:encoding}.
An empty child succeeds. Store one successful transition and the
corresponding child states, or record failure if all transitions fail.
Reuse this answer at every subsequent occurrence of the same state.

\paragraph{Recursive procedure.}
For clarity, the following pseudocode describes the computation of one
table entry. The enumeration bounds are given in Section~\ref{sec:encoding}.
\begin{quote}
\textsc{Solve}\((\sigma)\), where \(\sigma\) is the table entry with range \(J\).\par
1. If \(J\) is empty, return true. If \(\sigma\) is in the table,
return its stored value.\par
2. For every allowed pivot in \(J\), compute \(G_v\), the time
partitions and the coordinate lists. For every allowed choice of
rectangles, windows, indices and profiles, do the following.\par
\quad(a) Test geometric conflicts and the capacity budgets
\eqref{eq:capacities}; reject this choice if a test fails.\par
\quad(b) Solve the LP \eqref{eq:lp}; reject the choice if it is
infeasible.\par
\quad(c) Form the two child entries, rejecting the choice if the
representation bound is exceeded. Call \textsc{Solve} on both.\par
\quad(d) If both return true, store true and the transition; return true.\par
3. Store false and return false.
\end{quote}
At the root all inherited lists, profiles and reservations are empty.
Recursive calls always have strictly smaller ranges, so the procedure
terminates. When the root succeeds, stored transitions recover one
accepted tree and local feasible LP solutions.

\subsection{Producing the addresses}
Stop at the first successful trial and follow its stored choices
from the root. Solve the accepted local programs again to recover
the assignment fractions. Fix one tentative destination per job by
minimizing the conditional estimator in Section~\ref{sec:round}.
Transfer a job to overflow if its tentative cell exceeds $(1+3a)$
times its width at the job's start. Pack the retained jobs of each
cell and the combined overflow separately by Lemma~\ref{weighted}.
Use the common dilation and the overflow strip specified in
Section~\ref{sec:round}. These operations give permanent addresses.

\subsection{Terminology at a glance}
\begin{description}
\item[Slot, pivot, group.] A slot is an elementary interval between input endpoints. A pivot is a slot removed in a recursive split. The group consists of requests contained in the current range and covering the pivot.
\item[Row, level, cell.] A row is an address interval of width $R$; its chosen level determines its cell width $w_j$. A destination is an ordinary cell or the overflow.
\item[Explicit, small, overflow.] An explicit request has a fixed rounded rectangle occupying whole cells. A small request is eligible to share a cell. Overflow is a separate address strip for requests that cannot be kept in the main packing.
\item[Reservation window.] A consecutive time range during which a cell is protected from explicit rectangles for the small requests of one group.
\item[Fine block, precision block.] Consecutive slots with equal absolute or relative discretization indices, respectively (Table~\ref{tab:discretizations}).
\item[Upper load profile, record.] An upper load profile is a rounded capacity bound for one group and destination; a record describes a level crossing. Age is the number of splits since its source pivot.
\item[Comparison packing.] A feasible packing at the trial height used only for the proof, not supplied to the algorithm.
\end{description}

\section{Packing a cell with height-dependent charges}\label{weights}

The purpose of this section is to solve a simpler packing problem:
the jobs to be placed inside one cell have already been selected, and
only their lifetimes and heights matter. Bounding their simultaneous
load alone does not give a feasible DSA packing. We therefore construct
packed groups of jobs and make every group have the same height.
Such groups can then be allocated as equal-height intervals.

A \emph{box} has a lifetime and a height. It comes with a feasible
packing of its contents relative to its own bottom, with every
contained lifetime inside the box lifetime. Thus replacing a box
by its contents preserves feasibility. The load of a box counts
its full height at every slot of its lifetime.

Our packing procedure needs a bound at every slot of each intermediate
grouping, since the peaks of different groups may occur at different
times. Appendix~\ref{units} proves that unit requests can be put in
boxes of integer height $b\ge2$ with load at each slot at most
\[
 (1+4/z)L_{\rm in}(t)+2^{15}bz\log_2^2(2bz^2)
 \qquad(z\text{ an integer},\ z\ge2).
\]
For requests of a common height multiply the additive term by that
height. Recall that $V=\lambda_0 W$ and $s(v,W)$ is a power of two
bounded by $p$ and by $\sqrt{V/v}$.
\begin{lemma}\label{weighted}
For any rational $W>0$, a family of positive heights at most $\beta W$ can be packed in
height at most
\[
          \max_t\sum_{i:\,t\in I_i} c(h_i,W)+aW/2
\]
in polynomial bit time in $1/a$ and the binary input length.
\end{lemma}
\begin{proof}
\textit{Rounding the input heights.}
Use common box height $V$. For $s=s(v,W)<p$, we have
$V/(4s^2)<v\le V/s^2$. Round $v$ up to $V/(\kappa s)$
with $\kappa=\lfloor V/(sv)\rfloor\in[s,4s)$.
The inflation is at most $1+1/(s-1)$: indeed, for
$X=V/(sv)\ge s$, we have $\lfloor X\rfloor>X-1$, and thus
$V/(\lfloor X\rfloor s)\le v/(1-1/s)$. For $s=p$ use dyadic bands
$j\ge0$ defined by
\[
                V/(2^{j+1}p^2)<v\le V/(2^jp^2).
\]
Round up to $V/(2^j\kappa p)$ for $\kappa=\lfloor V/(2^jpv)\rfloor$
in $[p,2p)$. The same calculation with $X=V/(2^jpv)\ge p$ bounds the
inflation by $1+1/(p-1)$.

\paragraph{Combining equal heights.}
For $s=p$ process positive bands from largest index down,
applying Lemma~\ref{lem:unit} separately for each $\kappa$,
with group size two and accuracy parameter $p(j+1)^2$.
Here an input at band $j$ has height $V/(2^j\kappa p)$;
a box of height two in these units has height $V/(2^{j-1}\kappa p)$.
Thus its output enters precisely the class with index $j-1$
and the same $\kappa$. Include it with any original objects of
that class before processing that class. If there are no objects
in a class, do nothing. After the last positive band has been
processed, all surviving objects with $s=p$ have band index zero.
Now for every $s$, including $p$, the remaining heights have
form $V/(\kappa s)$. For each pair $(s,\kappa)$ apply the unit lemma with box height
$\kappa$ in units of the object height and accuracy parameter $s$.
Every output box then has height $\kappa\cdot V/(\kappa s)=V/s$.
Combine all outputs of this height for that $s$ by applying the
unit lemma again, with box height $s$ in these new units and
accuracy parameter $s$. The phrase ``box height'' refers to the
number of rows of the box: a row may be reused at disjoint times,
so a box may contain more jobs than its number of rows. These two steps
give exactly the same final box height for every $s$ (Figure~\ref{fig:grouping}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.58cm,font=\small,>=Stealth]
\foreach \x in {0,0.6,1.2,1.8} {\filldraw[fill=blue!18,draw=blue!60!black] (\x,0) rectangle +(0.45,.5);}
\node[align=center] at (1.1,-.8) {rounded height\\$V/(\kappa s)$};
\draw[->,thick] (2.4,.4)--(3.55,.4) node[midway,above]{$\kappa$};
\foreach \x in {3.8,4.5,5.2} {\filldraw[fill=blue!18,draw=blue!60!black] (\x,0) rectangle +(0.5,2);\foreach \y in {.5,1,1.5}{\draw[blue!50!black] (\x,\y)--+(0.5,0);}}
\node[align=center] at (4.75,-.8) {common height for class\\$V/s$};
\draw[->,thick] (5.95,1)--(7.2,1) node[midway,above]{$s$};
\filldraw[fill=green!18,draw=green!50!black] (7.5,0) rectangle (8.3,4);
\draw[green!50!black] (7.5,2)--(8.3,2);
\node[align=center] at (7.9,-.8) {final height\\$V$};
\node[align=center] at (4.2,4.3) {First group separately for each $(s,\kappa)$, then combine\\all resulting boxes of height $V/s$ for each $s$.};
\end{tikzpicture}
\caption{The two final grouping steps, shown schematically. Labels on arrows are box capacities in units of the previous objects. The actual grouping algorithms may put requests with disjoint lifetimes in the same row. The dyadic steps for tiny requests precede these two steps.}
\label{fig:grouping}
\end{figure}

As a numerical illustration of the heights alone, if $V=4096$, $s=32$
and $\kappa=48$, the rounded height is $8/3$. Grouping into boxes of
capacity 48 in the input units gives height $128=V/s$; grouping these
boxes into boxes of capacity 32 gives height $4096=V$. This illustrates the
algebra of the two stages rather than any assumption that all jobs overlap.

\paragraph{Accounting for the errors.}
At any slot the multiplicative factor on an original contribution
is bounded by
\[
 (1+1/(s-1))(1+4/s)^2
    \exp\left(\sum_{j\ge1}4/(s(j+1)^2)\right)
 \le \exp(13/s)\le1+32/s .
\]
The first inequality follows from $\ln(1+x)\le x$,
$1/(s-1)\le(32/31)/s$ for $s\ge32$, and
$\sum_{j\ge1}(j+1)^{-2}=\pi^2/6-1<0.65$. The exponent is
at most $(32/31+8+2.6)/s<13/s$. For the second,
$e^z-1\le ze^z$ and $13e^{13/32}<32$. Here $s\ge\min(p,2^{17}\ell_p)\ge32$. To see why these
factor bounds apply to all the original jobs simultaneously, fix one
slot $t$. Each grouping operation takes a nonnegative input load
$A(t)$ to an output load at most $\alpha A(t)+E$, where
$\alpha=1+4/z$ and $E$ is its additive error in address units.
Insert this inequality in the bound for the next operation.
An original contribution is multiplied by the factors on its
own subsequent sequence of grouping operations. An additive error
is multiplied only by the factors \emph{after} the operation that
produced it. There is no duplication: a resulting box is used as
one object in exactly one next operation. The displayed product
bounds the first kind of factor by the charge multiplier $1+32/s$.
It also bounds the second kind by $\exp(13/s)<2$.
This argument applies at each slot, including times when a box is
live but some of its contents are inactive, because Lemma~\ref{lem:unit}
already bounds that waste pointwise.

For detail, the appendix bounds the additive error of grouping
$b$ units at accuracy parameter $z$ by
$2^{15}bz\log_2^2(2bz^2)$ in units of input height.
In either final step the logarithm is at most $5\ell_p$ since $b<4p$ and $z\le p$.
For fixed $s$, the first step has $b=\kappa$, $z=s$ and
unit height $V/(\kappa s)$. Multiplying these three factors gives
$V$, so its additive cost for each $\kappa$ is at most
$2^{15}V(5\ell_p)^2$. There are at most $3s$ such values of
$\kappa$. In the second step $b=z=s$ and the unit height is $V/s$,
so the corresponding product is $Vs$. Its cost is at most
$2^{15}Vs(5\ell_p)^2$. Summing these two bounds over the powers
of two $s\le p$, and using $\sum s\le2p$, gives the stated total
for the last two stages.
For a positive band the logarithm is at most $6\ell_p(j+1)$.
There are at most $p$ types with unit height at most
$V/(2^jp^2)$. Since $b=2$ and $z=p(j+1)^2$ in a single type,
the additive error, summed over all types of this band, is at most
$2^{16}V(6\ell_p)^2 2^{-j}(j+1)^4$: one factor $(j+1)^2$
comes from $z$, and the second from the squared logarithm.
The sum of these errors over positive bands is bounded by
\[
   2^{16} V (6\ell_p)^2 \sum_{j\ge1}2^{-j}(j+1)^4
             \le 2^{16} V (6\ell_p)^2\cdot 768 .
\]
For the last inequality use $(j+1)^4\le4!\binom{j+4}4$
and $\sum_{j\ge0}2^{-j}\binom{j+4}4=2^5$.
The final two grouping stages contribute at most
$2\cdot4\cdot2^{15}(5\ell_p)^2Vp$ before amplification.
After adding the positive-band bound and multiplying by two,
all additive errors are at most
$2^{40}Vp\ell_p^2$. By substitution of $V=\lambda_0 W$,
this is $W/(2^{20}p)\le aW/2$, using $p\ge1024/a$.
We have therefore bounded the simultaneous load of final boxes at
every slot $t$ by $\sum_{i:t\in I_i}c(h_i,W)+aW/2$. For the equal boxes use one track of height $V$ per color.
At a start use a free track if possible and open a new track otherwise.
Whenever a new track is needed, all previous tracks are occupied at
that slot, so the resulting height equals the peak box load.
Expanding the boxes from the last grouping to the first gives the
individual addresses.
For the bit complexity, write $v_{\min}$ for the smallest
positive input height of this local packing problem. Every nonempty
dyadic band has index at most
\(1+\lceil\log_2(\max(1,V/v_{\min}))\rceil\), which is at most
a constant times the binary length of the local input and parameters.
The indices and rounded heights are computed using rational comparisons,
and the denominators are products of a power of two, integers at
most $4p$, and the denominator of $V$. At every grouping stage,
each output box contains at least one previous object and every previous
object is used once. Hence the number of objects never increases.
There are polynomially many grouping stages, each with integer
parameters $b\le4p$ and $z\le p(j+1)^2$. The box offsets are
integer multiples of the corresponding unit heights; expanding the
nested boxes uses sums of at most the number of stages of such
rational offsets. Each term has polynomial bit length and summing
polynomially many rationals preserves polynomial bit length
(for example by multiplying their denominators). Thus no operation
enumerates up to the numerical value of an original height.

\end{proof}

\begin{corollary}[Uniform small-request bound]
Let $L>0$ be the peak load of an instance. With the parameters
of Section~\ref{sec:alg}, put
\[
 \rho(a)=\min\{\beta,\lambda_0/p^2\}.
\]
If every height is at most $\rho(a)L$, a polynomial-time algorithm
constructs a packing of height at most $(1+a)L$.
Moreover $\rho(a)=\Theta(a^4/\log^2(2/a))$ as $a\to0$.
\end{corollary}
\begin{proof}
Use Lemma~\ref{weighted} with $W=L$. Every request is eligible
and $s(h,L)=p$, so its charge is $(1+32/p)h$. The lemma gives
height at most $(1+32/p+a/2)L\le(1+a)L$.
As $p=\Theta(1/a)$, for sufficiently small $a$ we have
$p>2^{18}\ell_p$, and the smaller quantity in the minimum
is $\lambda_0/p^2=1/(2^{60}p^4\ell_p^2)$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:small-main}]
The parameters $p,\ell_p,\lambda_0,\beta$ and the preceding corollary
are valid for any rational $0<a\le1/64$; they do not depend on the grid
of the main algorithm. For sufficiently small $x$, choose a dyadic
$a$ of order $x^{1/4}\sqrt{\log(2/x)}$ with a sufficiently large implicit
constant. To see the required inequality, write $t=\log(2/x)$.
For $a$ of this order, $a^4=\Theta(xt^2)$ and
$\log(2/a)=\Theta(t)$ as $x\to0$. By increasing the constant in $a$
we obtain $\rho(a)\ge x$. To implement this without computing irrational
powers, try $a=2^{-j}$ for $j=6,7,\ldots$ until $\rho(a)<x$ and take
the last successful value. The cutoff is nonincreasing as $j$ increases,
and the dyadic rounding changes the asymptotic bound by at most a constant.
If the first value already fails, then $x>\rho(1/64)>0$ is bounded below
by an absolute constant. For completeness, even without calling an
external approximation algorithm we can obtain a constant-times-$L$
packing in polynomial bit time in this case. Put $a_0=1/64$ and
$\rho_0=\rho(a_0)$. Pack the requests of height at most $\rho_0 L$
using Lemma~\ref{weighted} with $W=L$; as in the corollary their
packing has height at most $(1+a_0)L$. At any slot fewer than
$1/\rho_0$ of the remaining jobs can be active, since each has
height greater than $\rho_0 L$. Color their lifetimes greedily, in
increasing order of start, reusing a color once its last job has
ended. The number of colors is at most $\lceil1/\rho_0\rceil$.
Reserve a separate track of height $L$ for each color; every job
fits since $h_i\le L$. Appending these tracks gives height at most
$(1+a_0+\lceil1/\rho_0\rceil)L$, an absolute constant times $L$.
Since $x\in(\rho_0,1]$ in this case,
$x^{1/4}\sqrt{\log(2/x)}\ge\rho_0^{1/4}>0$; this also has the
required form, with a larger absolute constant in the $O(\cdot)$ term.
The known $3L$ algorithm~\cite{gergov99} is a far better fallback
in practice. In the successful-cutoff case the preceding corollary
gives the claimed height directly. Finally $L\le nh_{\max}$, so $x\ge1/n$ and
$1/a=n^{O(1)}$ in the small-height case. The number of trials is
$O(\log n)$ up to an absolute constant. All computations and the packing
algorithm therefore take polynomial bit time with an absolute exponent.
\end{proof}

The main scheme uses the more general charged bound, not this
uniform cutoff. This distinction is essential for the coefficient
three in the running-time exponent.

\section{Why the search is sound and when a grid exists}\label{sec:structure}
We first check what is guaranteed by an arbitrary successful search.
This will remain valid for every restriction imposed on the encoding.

\begin{lemma}\label{lem:search}
Every accepted search yields nonconflicting explicit rectangles and fractional
small assignments of simultaneous charged load at most $(1+a)w$ in each cell of width
$w$ and at most $(\eta+4a)T$ in overflow. Any ordinary cell used by a job is free
from explicit rectangles throughout its lifetime.
\end{lemma}

\begin{proof}
Fix an accepted tree, obtained by following the stored transitions
and solving their feasible local LPs. By the time-partition argument,
every job belongs to exactly one group. Every job in a group is
either represented by an explicit rectangle or has variables in
the LP with sum one. Thus no job is omitted or counted twice.

\emph{Geometric constraints.}
If two explicit jobs overlap in time, their nodes are comparable in
the ancestor relation: jobs in two incomparable nodes have disjoint
lifetimes because their ranges are disjoint. If the two nodes coincide,
their rectangles are checked together. Otherwise the earlier
rectangle survives in the state of the later node over precisely the
part of its lifetime inside that node's range. Hence the check at the
later node rules out the conflict. Consider next an explicit rectangle
and a small job assigned to cell \(b\) with positive fraction.
The small job's full lifetime is contained in its reservation window.
If the rectangle meets the job in time, the corresponding nodes are
again comparable. When the second of the rectangle and the window is
introduced, their spatial and temporal conflict is checked. Passing
the union of clipped windows to a child loses no forbidden time slot.
Therefore no explicit rectangle occupies the cell during the small
job's lifetime.

\emph{Load constraints.}
Let \(t\) be any slot, and let \(P(t)\) be the complete
root-to-slot path of the accepted tree. For each destination \(b\),
the fractional load at \(t\) is
\[
 \sum_{v\in P(t)}\sum_{i\in G_v:\,t\in I_i} c_{ib} x_{ib}
 \le \sum_{v\in P(t)} f_{vb}(t).
\]
Here explicit jobs have no fraction, or equivalently their
\(x_{ib}\) in this sum is zero. The inequality is exactly the
second part of \eqref{eq:lp}, summed over the path. At the node
whose pivot is \(t\), the right-hand side is at most
\((1+a)W_b\) for \(b>0\), and at most \((\eta+4a)T\) for \(b=0\),
by \eqref{eq:capacities}. No other group has an active job at \(t\).

The use of memoized table entries is justified separately by
Lemma~\ref{lem:state-sufficiency}.
\end{proof}

We next show why several address scales are useful. A fixed scale
can leave many jobs too large to share a cell and too small to
round cheaply. Independent choices in the rows spread this loss.

\begin{lemma}\label{lem:structure}
If $H\ge\OPT$, some choice of row levels, explicit placements and fractional
assignments of nonexplicit requests has charged cell loads at most their cell widths and
overflow load at most $(\eta+3a)T$ at every time.
\end{lemma}
\begin{proof}
In a feasible height-$H$ packing let $\bar y_i$ be the bottom of
request $i$. Associate with it the address interval
$[(1+4a)\bar y_i,(1+4a)(\bar y_i+h_i))$, called its envelope.
Its lifetime is unchanged. The envelopes of simultaneous requests
are disjoint because multiplication by a positive constant preserves
the order of their endpoints. They lie in $[0,T)$ and have height
$(1+4a)h_i$. We will reserve at most this height for each explicit job.
\paragraph{Placing the explicit rectangles.}
Explicit rectangles are placed inside their envelopes. If the envelope begins at $y$, choose the bottom $g\lceil y/g\rceil$
and height $g\lceil h/g\rceil$. Their sum is less than $y+h+2g$,
whereas the envelope ends at $y+h+4ah$. Thus the rounded rectangle
is inside its envelope whenever $2g\le4ah$. For a mandatory explicit request $g=w_1\le a^2R/2\le ah/2$.
For a row-specific explicit request $g=w_j\le ah$. Both fit inside the
envelope. For $h<aR$, send a request to overflow if its envelope strictly
straddles a row boundary. At a given time, each boundary has at most one
such request, so their combined demand is at most $maR=aT$.

\paragraph{Choosing the scales in the comparison.}
Independently choose each row level uniformly from
$\{1,\ldots,D\}$. A flexible request contained in that row is
ineligible by size when $\beta w_j<h_i<w_j/a$. These bands
are disjoint because $w_{j+1}/a<\beta w_j$.
For a small option at width $w_j$, plan to send the fraction
$h_i/c(h_i,w_j)$ to its ordinary cell and the remainder to
overflow. Count the latter even before testing cell boundaries.

Fix a slot and one active flexible request of height $v$ whose
envelope lies in a row. The expected
fraction lost by ineligibility is at most $\eta$. For eligible
small levels write $s_j=s(v,w_j)$. The fraction lost by
the extra charge is $1-h_i/c(h_i,w_j)=32/(s_j+32)\le32/s_j$.
If $s_j=p$ then $1/s_j=1/p$; otherwise the next power $2s_j$
is larger than $\sqrt{\lambda_0w_j/v}$, giving
$1/s_j<2\sqrt{v/(\lambda_0w_j)}$. Since
$1/s_j\le1/p+2\sqrt{v/(\lambda_0 w_j)}$ and the widths grow
by factors $B\ge4$ going backwards, we obtain
\[
  \eta\sum_{j:\,v\le\beta w_j}32/s_j
  \le 32/p+\frac{128\eta}{2^{18}\ell_p}\le a/4.
\]
Indeed the eligible indices form an initial segment. The last
square root is at most $1/(2^{18}\ell_p)$ and each preceding one
is at most half its successor. Also
$\eta/a\le\varepsilon/a\le256\ell_p$ and $32/p\le a/32$.
The two losses together thus have expectation at most
$(\eta+a/4)T$: multiply the expected lost fraction for each active
request by its height and sum; the total height is at most $H\le T$.
For a fixed slot, define the contribution of a row as the sum of
these lost heights among requests whose envelopes are wholly inside
that row. Every such request contributes at most its height, and
its envelope is disjoint from the other active envelopes in that
row. Hence their total height is at most $R$. The contribution of
one row depends only on that row's level, so the row contributions
are independent and lie between zero and $R$. We give a Chernoff calculation that also accounts for the nonzero
baseline loss \(\eta\). Normalize the row contributions by \(R\)
to obtain independent variables \(X_j\in[0,1]\), with
\(\mu=\sum_j\mathbb E X_j\le m(\eta+a/4)\).
For \(0\le z\le1\), convexity gives $e^{zx}\le (1-x)e^0+xe^z$ for $0\le x\le1$;
take expectations at $x=X_j$ to obtain
$\mathbb E e^{zX_j}\le1+(e^z-1)\mathbb E X_j$.
Use $1+x\le e^x$ and independence to obtain
$\mathbb E\exp(z\sum_j X_j)\le\exp((e^z-1)\mu)$.
Markov's inequality applied to the nonnegative random variable
$\exp(z\sum_jX_j)$ at threshold $\exp(zm(\eta+a))$ yields
\begin{align*}
 \Pr\left[\sum_j X_j\ge m(\eta+a)\right]
 &\le\exp((e^z-1)\mu-zm(\eta+a))\\
 &\le\exp\left(-3zam/4+z^2m(\eta+a/4)\right).
\end{align*}
For the last inequality use $e^z-1\le z+z^2$ for $0\le z\le1$
and $\mu\le m(\eta+a/4)$.
Choose $z=a/(4(\eta+a))\le1/4$. Since $\eta+a/4\le\eta+a$,
the exponent is bounded by
$-3ma^2/(16(\eta+a))+ma^2/(16(\eta+a))=-ma^2/(8(\eta+a))$. With our choice of \(m\) this is at most
\(-4Q\). A union bound over at most \(2n\) slots gives failure
probability at most \(2ne^{-4Q}<1\). Hence at least one choice of
row levels satisfies the bound at every time. The algorithm
enumerates all such choices rather than relying on randomization.

\paragraph{Cell boundaries.}

If a small envelope strictly straddles a cell boundary, send
the entire request to overflow instead. This increases the previously
planned overflow by at most its full height, not by an additional
charged height. At any slot, disjoint envelopes allow at most one
straddling envelope per boundary. This adds at most
$(R/w_j)\beta w_j=\beta R$ in that row at any slot.
The remaining fractions fit because a request of height $v$
contributes exactly $v$ to its cell in charged units.
An overlapping explicit rectangle would occupy the whole
cell and meet the envelope, which is impossible. The three contributions to overflow are at most
$aT+(\eta+a)T+\beta T\le(\eta+3a)T$.
\end{proof}

\section{A short description of a feasible search}\label{sec:profiles}
\noindent\textbf{Public and comparison-only quantities.}
The algorithm computes the groups, total group loads, fine and precision
partitions, grids of load values, and all coordinate lists from its input
and the pivot path. It enumerates profiles, indices and pivots subject to
fixed representation budgets and verifies only the geometric tests,
\eqref{eq:capacities} and \eqref{eq:lp}. In contrast, the comparison packing,
its assigned fractions, their errors and the weights for the two medians
are used only to establish existence. The algorithm neither computes these
quantities nor enforces the median conditions. It suffices that the two
medians occur in the public lists from which pivots are enumerated.

\subsection{Restricting the windows}\label{sec:menus}
In every cell used by a group, take the maximal interval containing
the pivot within the current range and free of all explicit
rectangles in the comparison packing. Every request of this group
using the cell lies within that interval because it covers the pivot.
We must shorten the interval to use only allowed boundaries.

Recall that $g_v$ is the total height profile of the group, and a
fine block has constant $\lfloor g_v/\theta\rfloor$.
Within one block the variation of $g_v$ is less than $\theta$.
For any subset of the group, its demand differs by
less than $\theta$ between any two slots of one block. Indeed all jobs
changing their activity on this side of the pivot change it in the same
direction. The same bound applies to each comparison destination.
Each nonexplicit job contributes at most its true height
to any one destination in this witness, despite the larger
charge used by the linear program. Moving a fraction to overflow
preserves this property.

Let $[u,v']$ be the original free interval. Retain the union of
whole fine blocks inside it. The pivot is a singleton, so the
retained interval is nonempty. The blocks kept are consecutive, and
their extreme endpoints are in $E_v$. Transfer to overflow every
remaining cell fraction whose request starts before the retained
interval or ends after it. For a request whose cell fraction was
$h_i/c(h_i,W_b)$ this simply sets the cell fraction to zero and the
overflow fraction to one. The assignment constraints remain satisfied,
and its increase of true overflow load is at most $h_i$.

If $u$ starts a block, no request is lost on the left. Otherwise
$u-1$ and the end of the block containing $u$ lie in the same
block. The total height of group requests starting from $u$
through that block end is less than $\theta$, by the variation
bound between those slots. On the right apply the same argument
backwards, using the start of the block containing $v'$ and
slot $v'+1$ when the block is cut.
These bounds are for total affected job height over the entire
group, not merely for the load at a cutting point. A job thus removed
might have been live much later than the cut, but its contribution at
any slot is at most its height. Taking the sum of heights of the two
sets (which may overlap) therefore bounds the loss at every slot. Each cell loses at most $2\theta$ per
group and at most $d$ groups contribute at a slot. Consequently the
additional overflow at any slot is at most
\[
          2d F\theta\le aT/32 ,
\]
since $F w_{\min}\le T$. Shrinking reservations maintains compatibility
with every explicit rectangle.

\subsection{Choosing the precision}\label{sec:adaptive-median}
A naive representation of each load profile uses all fine-block
boundaries. Although this gives small additive error, it takes too
many bits to list all changes inherited from ancestors. We now use
coarser time partitions for small load values. One cannot use a single
coarse partition everywhere: a cell might accumulate a large sum of
errors over many ancestors. The next lemma solves both problems.
Its first part bounds the total error in every single cell, its
second part bounds the number of cells for which we need a fine
partition. These two bounds will be used in different ways:
the first gives feasibility of the LPs, the second makes the
running time small. Recall that $u_i=(a/128)2^{-4i}$, and that
$b_i=(a/32)2^{-i}$ is an error allowance, independent of the cell.
\begin{lemma}\label{lem:accuracy}
For $H\ge\OPT$ one can choose the second pivot in each cycle and
a precision index $i_b$ for every local destination such that all
local programs and capacity checks pass and
$\sum_b(1+i_b)=O_a(M)$ at every node. The third pivot in a cycle
can be any allowed pivot.
\end{lemma}
\begin{proof}
\textit{Step 1: construct an upper profile for a single group.}
Fix the witness of Lemma~\ref{lem:structure}, trimmed as above at each
new pivot. Let \(\chi_b(t)\) denote the charged load of the fractions of the current group
assigned to destination \(b\),
in this comparison assignment (not an LP variable).
We choose an index \(i\) for this destination below. We first
explain the approximation for any fixed choice of index.
Suppressing \(v\) in the subscript of the load and writing
\(W=W_b\), set
\[
 \zeta_b(t)=\min\{\chi_b(t),u_i W\},\qquad
 e_{vb}(t)=\max_{s\in A_i(t)} \zeta_b(s)-\min_{s\in A_i(t)}\zeta_b(s),
\]
where $A_i(t)$ is the block of precision $i$ containing $t$. Let $C_b(t)$
be the maximum of $\zeta_b$ on that block. Let $\Pi_b(t)$ be the maximum of
$\chi_b$ on the fine block of $t$ if that maximum exceeds $u_iW$, and
zero otherwise. In other words, \(\zeta_b\) caps the true load at \(u_iW\);
\(C_b\) is an upper bound on this capped load, and \(\Pi_b\)
approximates only the higher values using the fine partition.
Each of these functions is monotone when moving towards the
pivot, because the true load is monotone and the blocks are
consecutive on each side. The two partitions need not be nested. In particular a coarse block
may begin inside a fine block. The fine maximum $\Pi_b$ is zero as
long as all true loads of its block are at most the cap; thereafter it
is positive and remains positive towards the pivot. This follows from
monotonicity of $\chi_b$, not from nesting of the partitions.
The maximum \(Y_b=\max(C_b,\Pi_b)\) satisfies
\[
 \chi_b(t)\le Y_b(t)\le \chi_b(t)+\theta+e_{vb}(t).
\]
For the lower bound, if \(\chi_b(t)\le u_iW\) then
\(C_b(t)\ge \zeta_b(t)=\chi_b(t)\); otherwise the fine-block maximum
exceeds \(u_iW\), so \(\Pi_b(t)\ge \chi_b(t)\). For the upper
bound, \(C_b(t)\le \zeta_b(t)+e_{vb}(t)\le \chi_b(t)+e_{vb}(t)\).
Also \(\Pi_b(t)\le \chi_b(t)+\theta\) from the fine-block variation
bound (or it is zero). Taking the maximum proves the upper
bound. All assigned jobs belong to the same group, so the
variation bounds remain true after sending some jobs to overflow.
Note that \(Y_b(t)\le W\), since the comparison loads in a cell
are at most \(W\), and those in overflow are at most \((\eta+3a+a/32)T<T\).

Round upwards on the grid consisting of zero and the distinct values
\[
 \tau_W\lceil q^j\rceil,\qquad
 \tau_W=aW/(64d),\quad q=1+a/64,\quad j=0,1,\ldots
\]
up to $2W$. Let \(\mathcal R_W(y)\) be the smallest grid value at least
\(y\). If \(y=0\), this is zero. If \(0<y\le\tau_W\),
it is \(\tau_W\). Otherwise set
\(j=\lceil\log_q(y/\tau_W)\rceil\). Then
\(y\le\tau_W q^j\le qy\), and taking the integer ceiling
of \(q^j\) adds less than \(\tau_W\).
For \(y\le W\) this candidate is less than \(2W\), so belongs
to the grid. In all cases
\[
                  y\le\mathcal R_W(y)\le qy+2\tau_W.
\]
We take \(f_{vb}(t)=\mathcal R_W(Y_b(t))\) as the upper
profile for this group.

The rounding map is nondecreasing and the two sides agree at
the pivot, because the pivot is a singleton in both partitions.
For illustration, consider a nondecreasing side with four slots
and true load values \(0.1,0.2,0.6,0.8\) in arbitrary units.
Suppose the cap is \(0.3\), one coarse block consists of the
first two slots, and the next coarse block consists of the last
two slots. The capped profile is \((0.1,0.2,0.3,0.3)\),
and its block maximum is \((0.2,0.2,0.3,0.3)\).
If the fine blocks are singletons, the upper part of the profile
is \((0,0,0.6,0.8)\). Taking the maximum gives
\((0.2,0.2,0.6,0.8)\), before rounding the values.
The coarse approximation is used only below the cap.
The error at the first two slots is bounded by the range \(0.1\)
of the capped profile there. Larger true loads are still described
on the fine partition.

There are $O_a(\ell)$ distinct levels. Rounding commutes with the
maximum. In particular the rounded profile has a low part from
$C_b$ on the new blocks and an upper part on the fine blocks.
Let $r_i$ be the rounding of $u_iW$. We retain the rounded $\Pi_b$
including its first positive level. It uses only grid levels at least $u_iW$. We need not only to
bound how many different levels are actually used, but also how
many levels of the grid lie above the cap (a jump may skip many
levels). If $u_iW\ge2\tau_W$, every grid value at least $u_iW$
comes from a power $q^j\ge u_iW/(2\tau_W)$, because the ceiling
adds less than one unit. Every grid value is at most $2W$, so
$q^j\le2W/\tau_W$. The ratio of the two bounds is $4/u_i$.
The number of powers in that interval is at most
$1+\ln(4/u_i)/\ln q=O_a(1+i)$, using $u_i=c_0 2^{-4i}$.
If $u_iW<2\tau_W$, then substituting the definitions gives
$d<4\cdot 2^{4i}$. In this case even the whole grid has
$O_a(1+\log d)=O_a(1+i)$ levels. In both cases the number of
possible high levels is $O_a(1+i)$. This is important for the
encoding argument. The two parts of the rounded profile are
combined before storage; the cap may itself round to the first
positive value of the grid.

\noindent\textit{Step 2: bound the error accumulated in each cell.}
The following choices are only for proving existence. They need no
access to the witness during the actual search. At a range $J$ let
\[
 E_{ib}(t)=\sum_{v\text{ strict ancestor using }i\text{ for }b}
                      e_{vb}(t),\qquad t\in J.
\]
Here $e_{vb}$ uses the block and the scale of its own source node.
For each \(b\) use the smallest index \(i\in\{0,\ldots,\ell\}\)
satisfying
\begin{equation}\label{eq:index-test}
              \max_{t\in J} E_{ib}(t)\le b_i W_b/2 .
\end{equation}
Such an index always exists: there are at most \(d\) contributing
ancestors and each summand is at most \(u_iW_b\). Using
\(d<2^\ell\) gives \(du_\ell\le c_0 2^{-3\ell}\le
2c_0 2^{-\ell}=b_\ell/2\).
We establish by induction over the search tree the following invariant
at entry to every current range: \(E_{ib}(t)\le b_iW_b\) for every slot \(t\) and every
pair \((i,b)\). Initially all sums are zero. If we use index
\(i\) for destination \(b\), the previous error in this index
is at most \(b_iW_b/2\) by \eqref{eq:index-test}, and the new
error \(e_{vb}(t)\) is at most \(u_iW_b\le b_iW_b/2\).
For unchosen indices the error does not change. Hence this invariant
holds on the current range even after inserting the new local profiles,
which is the form needed to check the local capacity inequalities.
Restriction to either child cannot increase any maximum. This proves the invariant.
The total error for destination \(b\), summed over the entire
path at any given slot, is at most
\[
                 \sum_{i=0}^\ell b_i W_b
              \le 4c_0 W_b\sum_{i\ge0}2^{-i}
               =8c_0 W_b=aW_b/16.
\]
This bound holds individually for every destination; it is not an
average over the cells. For example, index zero has allowance
$b_0W_b=aW_b/32$ and each new contribution at that index is at
most $u_0W_b=aW_b/128$. A node may use index zero only if
its strict ancestors have used no more than half of $b_0W_b$
at every slot in the node's range. If this condition fails,
the next index has a smaller error allowance but also a much smaller
possible new contribution. The induction ensures that none of the
index-specific budgets is exceeded.

\textit{Step 3: bound the aggregate pointwise error.}
We now show that only a small fraction of the destinations need
a large precision index. For a fixed index \(i\) and slot \(t\),
all destinations using \(i\) at one node have the same block. Let \(s_1,s_2\) be its first and last slots. Because all
loads are monotone in the same direction, the variation in one
destination is \(|\zeta_b(s_2)-\zeta_b(s_1)|\le
|\chi_b(s_2)-\chi_b(s_1)|\). Each request contributes to at most two destinations in the
comparison assignment, and its contribution to either is at most
its height. Summing over the destinations using this precision
is therefore at most \(2|g_v(s_2)-g_v(s_1)|\).
The relative-variation bound for the partition gives at most
\(2u_i(g_v(t)+H/d)\). Along the path the groups are disjoint,
so $\sum_v g_v(t)\le L\le H$. Hence
\begin{equation}\label{eq:point}
 \sum_b E_{ib}(t)
 \le 2u_i\sum_{v\text{ ancestor}}(g_v(t)+H/d)
 \le 2u_i(H+dH/d)=4u_i H .
\end{equation}
A pointwise sum is not enough for our purpose: different cells
might attain their maximum error at different slots of \(J\).
For instance, on a range of three slots three cells might have
errors $(1,0,0)$, $(0,1,0)$, $(0,0,1)$, respectively, in some
common units. At any slot their total is one, but the sum of
individual maxima is three. A cell fails the precision test if the
error is too large at even one slot; therefore we need a bound
on the sum of maxima, not on the maximum of the sums.
We therefore also bound the total variation of the errors.

\textit{Step 4: use the second pivot in a cycle to bound variation.}
For a function \(h\) on a consecutive range \(J=[l,r]\), its
total variation is \(\sum_{t=l+1}^r |h(t)-h(t-1)|\).
On the current range assign mass to each interior change coordinate
$t$ equal to the sum, over ancestors and destinations, of
$2^{2i}|e_{vb}(t)-e_{vb}(t-1)|$, with the index used for that term.
A weighted median is a coordinate with at most half the mass
strictly on either side. Use a weighted median of these coordinates on the second step of the
cycle, or the middle slot for zero mass. The numerical weights are \emph{not} public: they depend on the comparison
fractions. Only the set of possible median coordinates is public.
Indeed, each error is constant within each precision block, so its
interior changes occur at starts of such blocks (including the
separated pivot and the slot following it). All these coordinates
belong to the extended ancestor lists. If the total mass is positive,
one obtains a weighted median by taking the first coordinate at which
the cumulative mass reaches at least half the total. If the mass is
zero, the middle slot is allowed. Hence our finite pivot enumeration
includes the required choice.
The pivot itself is excluded from both children, as are the
changes incident to it. Every other interior change of a child
is strictly on the corresponding side of the pivot. Hence each
child retains at most half the old mass on this step. On any
step the new mass in either child is at most \(4c_0 T\). To see this,
consider a single destination and the one side of the source pivot
that contains the child. For successive blocks with first and last
slots $s_j,t_j$, the sum of their variations
$\sum_j|\zeta_b(t_j)-\zeta_b(s_j)|$ is no larger than the variation
of $\zeta_b$ over the whole side: monotonicity makes the differences
have one sign, and the intervening differences, omitted from the sum,
have the same sign. The entire variation is at most $u_i W_b$,
which is the range of possible capped values. The total variation of the
sequence of those nonnegative ranges is at most twice their sum.
In detail, for successive ranges $r_1,\ldots,r_k$ one has
$\sum_{j<k}|r_{j+1}-r_j|\le 2\sum_j r_j$.
Using $2^{2i}u_i\le c_0$ and $\sum_b W_b=2T$ gives $4c_0 T$. Let \(\mathcal V_h\) denote the total inherited mass at depth \(h\)
on an arbitrary path. At a split other than the second in a
cycle, \(\mathcal V_{h+1}\le \mathcal V_h+4c_0 T\); at the second split,
\(\mathcal V_{h+1}\le \mathcal V_h/2+4c_0 T\). Every three consecutive splits
include exactly one such median. Thus \(\mathcal V_{h+3}\le \mathcal V_h/2+12c_0 T\).
Initially \(\mathcal V_0=0\), \(\mathcal V_1\le4c_0 T\), and \(\mathcal V_2\le8c_0 T\).
Induction using the three-step recurrence gives \(\mathcal V_h\le24c_0 T\)
at every depth (including those between two medians).
\textit{Step 5: count the cells that need fine precision.}
Write \(l\) for the first slot of \(J\). For every \(t\in J\),
telescoping and the triangle inequality give
\[
 E_{ib}(t)\le E_{ib}(l)+
 \sum_{s=l+1}^{\max J}\ 
 \sum_{v\text{ ancestor using }i\text{ for }b}
       |e_{vb}(s)-e_{vb}(s-1)|.
\]
The right-hand side is independent of \(t\), so it bounds the
maximum over \(J\).
In the mass bound those changes have weight $2^{2i}$.
Dividing by this weight and adding \eqref{eq:point} at the first
slot gives
\[
 \sum_b\max_{t\in J}E_{ib}(t)
 \le 4u_iH+24c_0 T\,2^{-2i}.
\]
Every destination assigned index at least $i+1$ failed the test for
$i$, because the smallest passing index was selected. This statement
holds even though the tests themselves need not be monotone in $i$. Put \(W_{\min}=\min_{0\le b\le F}W_b\). Each failed destination accounts for
more than \(b_i W_{\min}/2\) in the preceding sum of maxima.
Since \(H\le T\), the number \(N_i\) of destinations assigned
index greater than \(i\) satisfies
\[
 N_i\le\frac{(4c_0 2^{-4i}+24c_0 2^{-2i})T}{2c_0 2^{-i}W_{\min}}
 =\frac{T}{W_{\min}}(2\cdot2^{-3i}+12\cdot2^{-i})
 \le 14M2^{-i}.
\]
Each destination of index \(i_b\) is counted once in every
\(N_i\) for \(0\le i<i_b\). Therefore
\(\sum_b i_b=\sum_{i=0}^{\ell-1}N_i\le28M\).
Because \(M=F_{\max}+1\) and \(W_{\min}\ge w_D\),
\(T/W_{\min}\le F_{\max}<M\).
This proves
\begin{equation}\label{eq:rare}
 \#\{b:\text{index at least }i+1\}=O_a(M2^{-i}),
 \qquad \sum_b(1+i_b)=O_a(M).
\end{equation}

\textit{Step 6: verify all capacity budgets.}
Recall that \(f_{vb}=\mathcal R_{W_b}(Y_b)\). At a fixed slot, summing $f_{vb}\le
q(\chi_b+\theta+e_{vb})+2\tau_W$ along the path counts each
assigned fraction at most once in the specified destination. Let $A_0$ be
the sum of the charged assigned loads in that destination so far. We have
$A_0\le W$, and $A_0\le (\eta+3a+a/32)T$ in overflow by the trimming bound.
The total excess is at most
\[
      (q-1)A_0+q(d\theta+aW/16)+2d\tau_W<aW/4.
\]
Indeed $d\theta\le aW/64$, $2d\tau_W=aW/32$, and
$q-1=a/64$. Dividing by $aW$ bounds the excess by
$1/64+5q/64+1/32<1/4$. For an ordinary cell this gives total profile load at most
\(W_b+aW_b/4\le(1+a)W_b\). For overflow it gives at most
\((\eta+3a+a/32+a/4)T<(\eta+4a)T\). These are exactly the two constraints
in \eqref{eq:capacities}. The comparison assignment itself,
with the fractions specified in the structural witness after trimming,
satisfies \eqref{eq:lp}, since every assigned job is eligible and
the rounded upper profiles dominate its load. All estimates
hold in each partial construction, before any future pivot is chosen.

Hence the only remaining issue is to show that the profiles obtained
in this construction have an admissible representation, which is the
subject of the following section. This proves the lemma.
\end{proof}

\section{Counting states and transitions}\label{sec:encoding}
We now specify the encoding used in the search. Any description
that fails to decode, uses a coordinate outside its source range,
or violates one of the transition tests is discarded. An inherited
change is always obtained by restricting an actual local choice.
It need not be guessed again. The third pivot of
each cycle is available to keep inherited lists short. Only the
existence argument uses the particular medians.

\subsection{Rectangles and windows}
Every inherited window endpoint is a boundary of the current
range or belongs to a fine coordinate list of an ancestor. There is
no need to store the identities of the ancestor windows individually:
a future explicit rectangle is forbidden precisely where their union
is present. Taking the longest prefix and suffix after every restriction
preserves that union, including the case in which they overlap. There are at most
$O(d(1+H/\theta))=O_a(d^2 F_{\max})$ such positions. Since only a
prefix and a suffix are kept per cell, the window cost is
$O_a(F\ell)$ bits. The same estimate applies to local windows.

In detail, there are at most four indices (two endpoints for
each of two clipped intervals) per ordinary cell, plus indicators
for empty intervals. The length of an index is
\(O(\log(2+d^2F_{\max}/a))=O_a(\ell)\), because
\(F_{\max}=O_a(Q)\) and \(Q=O(d)\). We use actual time
coordinates when testing a transition; the short lists are only
a representation for enumeration.

We also encode explicit jobs using short lists. At the current pivot
their heights are at least $h_*$. Among all input jobs active there,
at most $H/h_*=O_a(F_{\max})$ can meet this bound. Each inherited explicit job meeting the current range covers its
first or last slot: its lifetime also contains an ancestor pivot
outside the range and is consecutive. There are at most
\(H/h_*\) input jobs of height at least \(h_*\) active at
either boundary, since all the input jobs, not just the explicit ones,
have total load at most \(H\). Thus there are at most
\(2H/h_*\) candidate identities, computable from the input.
Similarly the bottom of every explicit rectangle is on a boundary
of the common finest grid of width \(w_D\), with
\(T/w_D=F_{\max}\) possibilities up to an additive one.
The actual grid of a rectangle's row, or the mandatory grid, is
known from its location and the fixed row choices. Store the
subset and each chosen grid location using
$O_a(F_{\max}\log(2+F_{\max}))$ bits per state or local choice, using
the input order of these known lists. Ancestor identities are thus
recoverable without storing any arbitrary input slot index.

\subsection{Encoding the changes that survive a split}

Write \(B_0=M\ell\). Our aim is to represent all the inherited
profile information at a node using \(O_a(B_0)\) bits, rather
than storing a full profile separately for each of its up to
\(d\) ancestors. We first describe how a single monotone
profile can be stored, then how to limit the number of surviving
changes, and finally how to count the joint descriptions.
We describe records that are kept only while their changes are
interior to the current range. Records belonging to
different ancestors need not be merged. For each of the two directions
and each destination also keep the exact sum at the first slot of
the range, in units of $\tau_W$. This costs $O_a(B_0)$ bits by the
capacity checks. For clarity, the first value of a directional sum is not generally
itself a rounded grid level; it is an integer multiple of $\tau_W$,
because it is a sum of such levels. Retaining it exactly is essential:
rounding the sum again at every split would introduce another error.
The index of a destination always refers to the same
fixed row choice throughout a path. A table entry contains the range,
the pivot path, the inherited rectangles and windows, and the two
directional load sums represented by their first values and their
records. It is true precisely when the algorithm can complete the
packing search on this range with these inherited data, subject to the
encoding bounds. The table stores a successful transition and the
two child entries whenever the answer is true.

\subsection{Representing a monotone profile}\label{sec:record-types}
Let \(0=v_0<v_1<\cdots<v_g\) be the ordered grid values of
one destination. When a profile takes the value \(v_r\), it
equals the sum \(\sum_{h=1}^r(v_h-v_{h-1})\).
Moving towards the pivot, the profile can only increase; each
level difference enters at most once. Thus a jump from
\(v_l\) to \(v_r\) can be represented by the level indices
\(l+1,\ldots,r\) and the position of that jump. Its changes can thus be
written as unit crossings of levels, even if several occur together.
The sign follows from the side of the pivot. In chronological order,
a crossing on the left of the source pivot adds $v_h-v_{h-1}$,
whereas a crossing on the right subtracts it. The coordinate is the
later slot of the two slots separated by the change in either case.
In particular the numerical difference is reconstructed from the index
of the level, not stored as a new independent parameter.
Recall from the previous section that \(r_i=\mathcal R_W(u_i W)\).
Call all grid values up to and including \(r_i\) low, and all
larger grid values high. This definition concerns load values,
not job sizes.
A low crossing of the maximum can occur on a fine boundary when
$\Pi_b$ first becomes positive. To handle this case economically, write
the low part of the maximum as the rounded $C_b$ raised to $r_i$
on the positive support of $\Pi_b$. This support is a single terminal
segment towards the pivot on each side.
All low crossings there that occur at the first positive slot of
$\Pi_b$ form one consecutive set of level indices. Store them as one
exceptional record giving their two extreme indices and the fine
coordinate. Away from this transition every low crossing uses a
boundary of a public block of index $i$. Indeed, before the first
positive fine maximum the rounded profile is the rounded $C_b$;
afterwards its low part is constant at $r_i$, including the case
where the rounded fine maximum equals exactly $r_i$. Thus no other
fine coordinate can create a low crossing. Store each such crossing
as an ordinary record. Every high crossing is on a fine boundary, since the rounded $C_b$
never exceeds $r_i$, and is stored separately as an exceptional record.
The number of possible high levels is the number of grid values
strictly larger than $r_i$, not the number of fine blocks. Figure~\ref{fig:records} illustrates the distinction. These rules also
cover coincident changes by using the exceptional record for the
entire low jump at the transition. A side can be read in reverse
order when needed, using the coordinate of the later slot in
chronological order for a change.

For example, if the low levels end at index 5 and a fine
transition raises the level from 2 to 7, one exceptional
record covers indices 3 through 5, and two more record the
crossings of levels 6 and 7. The same jump therefore uses
three records even if the fine coordinate is absent from the
coarser list.

The precision index and the pivot level for each destination cost
\(O(M\log(2+\ell)+M\log(2+G))=O_a(B_0)\) bits, where \(G\)
is the number of grid levels; here \(0\le i_b\le\ell\) and
\(G=O_a(\ell)\). For a new side there are \(O_a(M)\) exceptional records by
\eqref{eq:rare}. Indeed destination \(b\) has at most one exceptional record
for the initial jump through low levels, and at most
\(O_a(1+i_b)\) for all high crossings, by the grid bound
in Step 1. Summing over \(b\) and using \eqref{eq:rare} gives the
bound. Each destination has at most $G=O_a(\ell)$ ordinary
records \emph{on one side}, since each level is crossed at most once
when moving towards the pivot. Each such record has weight $1+i_b$. Their total weight is bounded
by \(G\sum_b(1+i_b)=O_a(M\ell)=O_a(B_0)\). Give each exceptional record weight $\ell$.
A whole new side has weight at most $C_a B_0$ for a fixed constant
$C_a$. To specify a local profile, store its pivot value and the
two lists of changes, including changes adjacent to the pivot.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.83cm,y=.53cm,font=\small,>=Stealth]
\fill[blue!6] (0,0) rectangle (11,4);
\foreach \y in {0,...,8}{\draw[gray!40,dashed] (0,\y)--(11,\y);\node[left] at (0,\y){$v_{\y}$};}
\draw[blue!55!black,dashed,thick] (0,4)--(11,4);
\node[anchor=west] at (11.06,4){$r_i=v_4$};
\foreach \x in {0,...,11}{\draw[gray!60] (\x,0)--(\x,-.12);}
\foreach \x in {1,3,6,9,11}{\draw[blue!60!black,very thick] (\x,0)--(\x,-.22);}
\draw[very thick] (0,0)--(3,0)--(3,2)--(6,2)--(6,3)--(8,3)--(8,6)--(9,6)--(9,7)--(11,7)--(11,8);
\foreach \x/\y in {3/1,3/2,6/3}{\fill[blue!70!black] (\x,\y) circle (.10);}
\fill[orange!90!black] (8,4) circle (.12);
\foreach \x/\y in {8/5,8/6,9/7,11/8}{\fill[red!65!black] (\x,\y) circle (.10);}
\node[above,align=center] at (3.1,3.8){ordinary\\crossings};
\draw[->] (3.4,3.55)--(3.05,2.1);
\node[align=center] at (5.8,6.5){exceptional\\low jump};
\draw[->] (6.4,6.1)--(7.92,4.1);
\node[align=center] at (9.5,2){exceptional high\\crossings};\draw[->] (9.5,2.7)--(8.1,5.05);
\draw[->] (0,-.45)--(11.5,-.45) node[right]{slot};\node[below] at (11,-.45){pivot};
\node[below,blue!60!black] at (4.6,-.65){thick ticks: precision-$i$ boundaries};
\end{tikzpicture}
\caption{Records for an increasing side of a rounded profile. Ordinary low crossings use coarse boundaries. At the first positive fine-block maximum, the low jump is encoded once; the high crossings use one exceptional record per level. The grid is drawn with equal spacing only to display its indices.}
\label{fig:records}
\end{figure}

\subsection{Restriction to a child range}
In a child, only the changes interior to that child survive.
The exact first values in the child are obtained by evaluating and
adding the profiles before restriction. No new interior changes
are caused by clipping. In particular, if a record with coordinate
$t$ lies at the first slot of the child, its contribution is already
included in that first value, and it is not stored as an interior
change. If it lies at the last slot of the child and the child has
at least two slots, it is still an interior change. Keep the individual
records even when several sources change at the same coordinate;
this permits assigning them different ages. The states are stored
with canonical orderings of these records, so two equal descriptions
can be recognized by comparing their stored data.

\subsection{Bounding the weight of inherited records}
In an inherited list define the age $j\ge1$ as the current depth
minus the depth of the source pivot. Multiply each weight by
$\gamma^j$ with $\gamma=6/5$. At the third step of the cycle use
a weighted median of the interior change coordinates with these
weights, or the middle slot for an empty list. The coordinates are
available in the path coordinate lists. For a pivot at $t$, the left
child can retain records at coordinates strictly smaller than $t$,
and the right child can retain records at coordinates strictly greater
than $t$ (in fact at least $t+2$). A change at $t$ or $t+1$ cannot
be interior to either child. The weighted median property thus implies
that each child retains at most half the old weight before aging. On all steps weights grow by $\gamma$ and at most
$\gamma C_a B_0$ new weight is inserted into a given child: only
one side of the current pivot enters that child, and a new side has
weight at most $C_a B_0$ before aging. For a formal bound let \(A_h\) be the total aged inherited
weight at depth \(h\) before the local choice. Every split
satisfies \(A_{h+1}\le\gamma A_h+\gamma C_aB_0\); at the
third split in a cycle replace the first term by
\(\gamma A_h/2\). Combining three successive splits gives
\[
 A_{h+3}\le (\gamma^3/2)A_h+
                 3\gamma^3C_aB_0 .
\]
Since \(\gamma^3/2=108/125<1\), this recurrence starting from
zero implies a uniform bound \(A_h=O_a(B_0)\) for all depths.
Indeed, put $\xi=\gamma^3/2$ and $C=3\gamma^3 C_aB_0$.
For any residue class of $h$ modulo three, a bound at depth $h$
of at most $C/(1-\xi)$ implies the same bound at $h+3$, because
$\xi C/(1-\xi)+C=C/(1-\xi)$. The bounds for depths zero,
one and two follow directly from the one-step recurrence.
In particular $C/(1-\xi)=3\gamma^3 C_a B_0/(1-\gamma^3/2)$
is a valid uniform budget. In particular there are at
most $O_a(M)$ inherited exceptional records, each encodable in
$O_a(\ell)$ bits including age, destination, coordinate and levels.
This argument applies to the comparison path simultaneously with the
variation bound, since the two median rules use separate steps.

\subsection{Counting and encoding ordinary records}
An ordinary record belongs to a class $(j,i)$ given by age and
precision index. Include age zero for local choices. Each class can
be viewed as a subset of a universe of size
\[
                      U_i\le C'_a B_0 2^{4i}.
\]
Here is an explicit encoding. For each destination and side, take the
subset of crossed low level indices. Number the admissible boundary
coordinates in the order \emph{towards} their source pivot: on its
left side this is chronological order, and on its right side it is
reverse chronological order. Each boundary coordinate itself is
still represented by the later slot of its two adjacent slots.
Now read the surviving crossings in increasing order of their level
indices. Monotonicity toward the source pivot guarantees that the
sequence of boundary indices in this order is nondecreasing,
with repetitions allowed. Suppose the sequence has length \(s'\) and the maximum
available boundary index is \(r'\). If the indices are
\(z_1\le\cdots\le z_{s'}\), then
\(z_1+1<\cdots<z_{s'}+s'\) and all resulting integers belong
to \(\{1,\ldots,r'+s'\}\). This is an injective representation:
sort the chosen integers and subtract the ranks. Here
\(r'=O_a(2^{4i}\ell)\) and \(s'\le G=O_a(\ell)\).
The two subsets for each destination and side therefore lie in
disjoint copies of a universe of size \(O_a(2^{4i}\ell)\);
with \(M\) destinations this proves the claimed bound on \(U_i\).
For example, suppose levels \(2,4,5\) cross at boundary indices
\(1,1,3\). The two subsets are \(\{2,4,5\}\) (levels) and
\(\{2,3,6\}\) (boundary indices plus ranks). Decoding recovers
the repeated index 1 and pairs each coordinate with its level. The rank in this encoding starts at one. To decode, sort the
second subset and subtract the ranks, then pair the resulting
coordinates in order with the sorted first subset. The two subsets for a particular destination and side must have the
same cardinality. A decoder rejects a code if the cardinalities differ,
if subtracting the ranks gives indices outside the source list,
or if a decoded change lies outside the relevant range. These checks
are purely combinatorial. Use disjoint copies
for the two subsets, the sides and all destinations. The age identifies
the original group and its public blocks from the path. Deleting
records under restriction preserves both orderings. No initial level
for a particular ancestor is necessary, since the first values of
the two directional sums were kept. For example, if the decreasing
sum at the first slot is $12\tau_W$ and two surviving source records
at the next slot have grid differences $2\tau_W$ and $3\tau_W$,
then its value at the next slot is $7\tau_W$, regardless of how the
initial $12\tau_W$ was distributed among the sources. Future
restrictions and capacity checks require only this sum and the sources
of the surviving changes. The combined subset has twice as many members as there are
ordinary records in the class. Records of differing source ages
or precisions are encoded in disjoint universes. In particular a
source need not have records for every destination. The universe
still contains all destinations; its subset chooses exactly the
ones with surviving records.

If $k_{ji}$ denotes the size of this combined subset, the weight
bound implies
\[
                \sum_{j,i}(1+i+j) k_{ji}=O_a(B_0),
\]
Indeed each record has aged weight \((1+i)\gamma^j\).
The inequality \(1+i+j\le(1+i)(1+j)\le6(1+i)\gamma^j\)
holds for every \(i,j\ge0\). (The bound
\(1+j\le6\gamma^j\) follows by induction from \(j=4\)
on, checking \(j=0,\ldots,4\) directly.)
Each record contributes two selected elements. More explicitly, its
contribution to the left-hand side is $2(1+i+j)$, while its aged
weight is $(1+i)\gamma^j$. The inequality above bounds the former
by 12 times the latter. Thus the total aged local and inherited
weight bounds the sum, irrespective of how many classes are nonempty. Assign price
\(6(1+i+j)\) to each selected element. This price is a counting
device; we do not require a separate fixed-length binary code for
each element. The number of subsets across all classes with
total price at most $A_a B_0$ is bounded by
\[
  2^{A_a B_0}\prod_{j,i}
  (1+2^{-6(1+i+j)})^{U_i}
  \le 2^{O_a(B_0)}.
\]
To see the first inequality, expand the product. A subset of
price $p$ contributes $2^{-p}$, which after multiplication by
$2^{A_a B_0}$ is at least one whenever $p\le A_a B_0$.
For the second inequality take the natural logarithm of the
product and use \(\ln(1+x)\le x\) for \(x\ge0\).
Its logarithm is at most
\[
 \sum_{j,i} U_i2^{-6(1+i+j)}
 \le C'_a B_0\,2^{-6}
      \sum_{i=0}^\infty 2^{-2i}\sum_{j=0}^\infty 2^{-6j}
 = O_a(B_0).
\]
Both geometric series converge to absolute constants. Exponentiating
therefore bounds the product by \(2^{O_a(B_0)}\). Notice that the
factor $2^{4i}$ from the fine coordinate list is canceled by the
factor $2^{-6i}$ in the price; the resulting geometric series is
convergent. The factor $2^{-6j}$ similarly pays for the source age.
This is the crucial reason that we do not pay an extra $\ell$ factor
for an independent coordinate of each surviving ordinary record.
The price budget factor \(2^{A_aB_0}\) has the same form.
For a small example, if the universe consists of three elements of prices
$6,6,12$, multiplication of $(1+2^{-6})^2(1+2^{-12})$ gives eight terms,
one per subset (including the empty set). With budget $12$, the empty set,
the three singleton sets and the pair of price-six elements each contribute
at least one to the product multiplied by $2^{12}$. The other subsets
contribute positive terms; hence this weighted product bounds the number
of admissible subsets without having to classify them individually. This count includes the choice of the
nonempty classes. Enumerate subsets in increasing element order,
pruning beyond the price limit. Every partial subset is itself
counted, and the total universe has polynomial size. The same
count therefore bounds generation time up to polynomial factors.

\subsection{Enumerating states and reconstructing a solution}
The algorithm enumerates pivots, explicit rectangles and windows as in
Section~\ref{sec:alg}, and local
profiles by the records just described. It discards malformed
codes and checks monotonicity, grid values, capacity, rectangle
and window conflicts and the original local linear program.
The comparison-only quantities $\chi_b,e_{vb},E_{ib}$ never enter a
feasibility test. In particular the search need not verify that a
guessed pivot bisects their variation. It enforces the middle-slot
steps, the depth bound and the stated size bounds on lists and
subset prices. The comparison choices above survive all bounds.
All list bounds can be fixed in advance, without knowledge of a
comparison packing. The proof
of \eqref{eq:rare} gives the explicit budget
\(29M\) for the sum of \(1+i_b\). For the new weight $C_a B_0$,
let $G$ count the grid levels and $G_i$ count those at least
$u_i W$. These counts are independent of $W$. Use the index
sum bound times
$\max_i\{G+\ell(1+G_i)/(1+i)\}$ per side. The resulting
bound is $O_a(B_0)$. For the inherited weight use
$3\gamma^3 C_a B_0/(1-\gamma^3/2)$ by grouping contributions
according to their age in triples. A price bound of 72 times the
combined weight of both local sides and the inherited list suffices, as
$1+j\le 6\gamma^j$.

For unambiguous enumeration, first choose the local precision
indices and pivot levels. Next enumerate the lists of exceptional
records of total weight within the bound, and the subsets of ordinary
records of total price within the bound. Decode to ordered changes;
reject choices with invalid level crossings or nonmonotone profiles.
In child states their inherited records are generated by restriction
rather than guessed afresh. A finite list universe can be enumerated
by recursively adding its next elements in increasing order and
pruning whenever the budget is exceeded. The enumeration tree
visits only subsets within the budget, each with a polynomial
number of possible extensions. Thus the bound on the number of
subsets also bounds the enumeration time up to polynomial factors.

Index the dynamic programming table by the path code, clipped windows, surviving explicit jobs,
first values and inherited records. Child lists are obtained by
retaining interior crossings and increasing their ages. The exact
sums and windows determine every obligation of earlier linear
programs. A successful child can thus replace another continuation
at the same table entry. This argument uses only the actual capacities,
not the comparison estimates. The pivot path costs $O_a(d\ell)$
bits. The explicit placements and the windows cost
$O_a(F_{\max}\ell)$ bits. Together with the subset count, the
number of table entries and the number of local choices per entry are both
$2^{O_a(d\ell)}$. All rational grid, coordinate list and LP computations take
polynomial bit time per transition for fixed $a$. The row choices
and height guesses are absorbed, giving
\[
       \LL^{O(1)}2^{O_a(d\ell)}
       =\LL^{O(1)}(n+2)^{O_\varepsilon(1+\log\log(n+3))}.
\]
Keep one successful transition and its child entries per feasible
state. Backtracking uses at most $2n$ pivots, and resolving their
linear programs gives the fractional assignment used in
Section~\ref{sec:round}. Together with Lemma~\ref{lem:accuracy}
this proves that some search succeeds whenever $H\ge\OPT$.

\section{Rounding the assignments and repacking}\label{sec:round}
Use \(\widehat\beta=2\beta\). The definition of \(\beta\) gives
\(c_{ib}\le\widehat\beta W_b\), \(\widehat\beta\le a/2\), and
\(\exp(2-a^2/(16\widehat\beta))\le a/8\).
For the last inequality, \(p\ge1024/a\) and \(\ell_p\ge1\)
imply \(a^2/(16\widehat\beta)\ge 2^{111}\ell_p^4\);
also \(\ln(8/a)\le\ell_p\ln 2\). These generous constants
avoid any numerical precision issue.

The following rounding lemma is stated independently of the address
grid. Its hypotheses describe only demands, interval lifetimes,
fractional assignments and capacities.

\begin{lemma}\label{lem:chronological-alteration}
Assume $0<a\le1/64$, $0<\widehat\beta\le a/2$, and $\exp(2-a^2/(16\widehat\beta))\le a/8$. Let ordinary destinations have capacities \(W_b\le R\) summing to
\(T\), and let each allowed assignment have charge
\(h_i\le c_{ib}\le\widehat\beta W_b\); every job is eligible for overflow with charge
\(h_i<aR\). Assume a rational fractional assignment of every job to
eligible destinations with ordinary charged loads at most
\((1+a)W_b\) and overflow load at most \((\eta+4a)T\), with
\(0<\eta\le1/2\), and \(2ne^{-aT/R}<1/4\).
Then one can deterministically assign
the nonexplicit jobs to their allowed cells or to overflow in polynomial
bit complexity for fixed $a$. Each ordinary cell of width $w$ has charged load at
most $(1+3a)w$ and the combined overflow has load at most $(\eta+6a)T$.
\end{lemma}
\begin{proof}
\textit{Step 1: independent tentative assignments and alteration.}
For every nonexplicit job \(i\), independently choose one
destination according to its fractional assignment in the LP.
Write \(X_{ib}=1\) if the chosen destination is \(b\), and
zero otherwise. Thus \(\mathbb E X_{ib}=x_{ib}\) and
\(\sum_b X_{ib}=1\). Independence is across jobs, not across
destinations of the same job. The randomized procedure is used to
derive an estimator; at the end of the proof we make every
choice deterministically. Set $\lambda=1/R=m/T$. Write \(Z_b(t)=\sum_{i:t\in I_i}c_{ib}X_{ib}\) for the
tentative load in destination \(b\) at slot \(t\),
including the LP overflow destination \(b=0\).
By the hypotheses on the fractional loads,
\(\mathbb E Z_b(t)\le(1+a)W_b\) if \(b>0\) and
\(\mathbb E Z_0(t)\le(\eta+4a)T\). For an ordinary cell $b$ of width $W_b$ let
$K_b=(1+3a)W_b$. If $i$ chose ordinary cell $b$, reject it to overflow
when \(Z_b(l_i)>K_b\), where \(l_i\) is its first occupied slot.
This test uses all tentative jobs active in that slot, including all
jobs starting there. Every set of retained jobs active at a slot
has total charge at most $K_b$. To see this, choose one with the latest start
among them. All the others were tentatively active at that start:
they start no later than the selected job and are all still active
at the slot under consideration. Since the selected job was not
rejected, their aggregate charge is at most the tentative load
at that start, which is at most \(K_b\). Thus the ordinary-cell
bound holds deterministically for every outcome of the tentative
choices. It remains to control the overflow caused by all these
rejections, at every slot.

\textit{Step 2: construct exponential upper bounds for overflow.}
Let \(J_b(t)\) be the total height of rejected jobs active at
\(t\) whose tentative destination was \(b>0\). The total
overflow at slot \(t\) is
\(Z_0(t)+\sum_{b=1}^F J_b(t)\). Put $\vartheta_b=a/(16\widehat\beta W_b)$ and use
the local functions
\[
 \begin{split}
 \Psi_0(t)&=\exp(\lambda Z_0(t)),\\
 \Psi_b(t)&=1+\lambda\sum_{i:\, t\in I_i}h_i X_{ib}
   \exp\bigl(\vartheta_b(Z_b(l_i)-K_b)+\lambda Z_b(t)\bigr),\qquad b\ne0 .
 \end{split}
\]
Unavailable destinations have zero indicators. Each function is nonnegative and
nondecreasing in the indicator variables for its own cell. Moreover
$\Psi_b(t)\ge \exp(\lambda J_b(t))$. The reason for using a
product of two exponentials in a summand is that the rejection is
determined at the job's start, while the overflow is measured at
slot $t$, possibly much later. A bound on the probability of
congestion at $t$ alone would not control the rejected demand at $t$. To verify the latter bound, use \(e^x-1\le xe^x\) for
\(x\ge0\), insert the definition
\(J_b(t)=\sum_{i:t\in I_i}h_iX_{ib}\mathbf 1_{\{Z_b(l_i)>K_b\}}\),
and use \(J_b(t)\le Z_b(t)\). A rejection indicator is at most
\(\exp(\vartheta_b(Z_b(l_i)-K_b))\), both when it equals one
and when it equals zero. Consequently
\[
 e^{\lambda J_b(t)}-1
 \le \lambda\sum_{i:t\in I_i}h_iX_{ib}
       \exp(\vartheta_b(Z_b(l_i)-K_b)+\lambda Z_b(t)),
\]
which is precisely \(\Psi_b(t)-1\).
These upper bounds depend only on the indicators of their own
destination, which is necessary for the derandomization.

\textit{Step 3: bound the initial expectations.}
We first bound the ordinary destination factors, then the
factor for the LP overflow destination. Conditional on $X_{ib}=1$ of
positive probability, the independent contributions of the other jobs
to any $Z_b(u)$ are unchanged. The conditional mean at any slot $u$ is
at most $(1+a+\widehat\beta)W_b\le(1+3a/2)W_b$. The summands have size at
most $\widehat\beta W_b$. For a sum $Z$ of independent nonnegative
Bernoulli contributions bounded individually by $d_0$, the elementary
inequality $e^z-1\le z(1+z)$ for $0\le z\le1$ gives
\[
     \mathbb E e^{vZ}\le\exp\bigl(v(1+v d_0)\mathbb E Z\bigr)
        \qquad(0\le v d_0\le1).
\]
Indeed a term taking value $h$ with probability $p$ and zero
otherwise contributes $1+p(e^{vh}-1)\le\exp(pvh(1+vd_0))$.
Multiply over the independent terms. This includes $p=1$. Since
$2\vartheta_b\widehat\beta W_b=a/8$ and $2\lambda\widehat\beta W_b\le2\widehat\beta$,
this estimate, with the preceding conditional mean, gives the
following two bounds. In the first one the unshifted exponent has
upper bound \(2\vartheta_b(1+a/8)(1+3a/2)W_b\); subtracting
\(2\vartheta_b K_b\) gives at most \(-2\vartheta_b aW_b\).
In the second one we use
\(2\lambda(1+2\widehat\beta)(1+3a/2)W_b\le4\lambda W_b\)
and \(W_b\le R\), so that \(\lambda W_b\le1\).
\[
 \begin{split}
 \mathbb E[e^{2\vartheta_b(Z_b(l_i)-K_b)}\mid X_{ib}=1]
       &\le e^{-2\vartheta_b a W_b},\\
 \mathbb E[e^{2\lambda Z_b(t)}\mid X_{ib}=1]&\le e^{4\lambda W_b}
       \le e^4 .
 \end{split}
\]
Here $(1+a/8)(1+3a/2)\le1+2a$ and
$(1+2\widehat\beta)(1+3a/2)\le2$ for the chosen $a$.
The factors at the two times need not be independent.
By Cauchy--Schwarz, conditionally on \(X_{ib}=1\), their
product has expectation at most the product of the square roots
of their second moments. Explicitly, for
$A=e^{\vartheta_b(Z_b(l_i)-K_b)}$ and $B=e^{\lambda Z_b(t)}$,
$\mathbb E[AB\mid X_{ib}=1]\le
(\mathbb E[A^2\mid X_{ib}=1]\mathbb E[B^2\mid X_{ib}=1])^{1/2}$.
The bound holds without independence of $A$ and $B$. By the two displayed bounds this is
at most \(\exp(-\vartheta_b aW_b+2)\le a/8\).
Multiplying by the probability \(x_{ib}\) explains why the
leading indicator \(X_{ib}\) in \(\Psi_b(t)\) contributes a factor
\(x_{ib}\) to its expectation. Summing over the active jobs gives
the bound below, using \(\sum_{i:t\in I_i}h_ix_{ib}\le\sum_{i:t\in I_i}c_{ib}x_{ib}\le(1+a)W_b\).
Consequently
\[
     \mathbb E \Psi_b(t)\le
     1+\lambda(a/8)(1+a)W_b\le\exp(\lambda a W_b/4).
\]
For destination zero, each job has $h_i<aR$, and
$\mathbb E Z_0(t)\le(\eta+4a)T$. The same elementary estimate yields
$\mathbb E \Psi_0(t)\le\exp(\lambda(1+a)(\eta+4a)T)$.

\textit{Step 4: a pessimistic estimator and its initial value.}
For every remaining job, introduce auxiliary independent Bernoulli
indicators for every destination, with their original marginal
probabilities. The auxiliary measure is a product over all
unfixed jobs and destinations; under that measure an unfixed job
may have zero, one or several indicators equal to one. It is not
a feasible random assignment. The actual fixing always selects
exactly one destination, and then all indicators for that job become
constants. The auxiliary measure is used only to compute a bound. Fixed indicators are constants.
A partial fixing \(\mathcal A\) specifies the chosen destinations
of some of the jobs; all other indicators retain their auxiliary independent
Bernoulli distributions. A pessimistic estimator (see Raghavan~\cite{raghavan}) here means a
function of these fixed choices that is initially less than one,
can be kept less than one while fixing the remaining choices,
and at a complete fixing is at least one whenever a capacity
bound is violated. We use
\[
  \Phi(\mathcal A)=\sum_t e^{-\lambda(\eta+6a)T}
          \prod_{b\ge0}\mathbb E\bigl[\Psi_b(t)\mid\mathcal A\bigr].
\]
The sum is over at most \(2n\) slots. Initially the product
at any slot is at most
\(\exp(\lambda(1+a)(\eta+4a)T+\lambda aT/4)\), since
\(\sum_{b>0} W_b=T\). After multiplication by
\(\exp(-\lambda(\eta+6a)T)\), its exponent is at most
\(\lambda aT(-7/4+\eta+4a)\le-\lambda aT\),
using \(a\le1/64\). Hence \(\Phi(\varnothing)\le
2n e^{-\lambda aT}=2n e^{-am}<1/4\) for our choice of \(m\).
We do not incorrectly assume that the destinations are independent:
\(\Phi\) is defined as a product of local expectations, not as the
expectation of their product. \textit{Step 5: fix one job without increasing the estimator.}
Choose any remaining job. Its possible destinations are mutually
exclusive.
For one slot, let $g_{b0},g_{b1}$ be the conditional expected local
factors when that job is respectively absent from and present in $b$.
Monotonicity gives $g_{b1}\ge g_{b0}$. For unavailable choices one
may put $g_{b1}=g_{b0}$. If the job chooses $b$ with probability $p_b$,
then
\[
 \mathbb E_{\rm choice}\prod_b g_{b,X_b}
 \le \prod_b\bigl(g_{b0}+p_b(g_{b1}-g_{b0})\bigr).
\]
To see this explicitly, let \(d_b=g_{b1}-g_{b0}\ge0\).
The left-hand side is exactly
\[
 \sum_b p_b(g_{b0}+d_b)\prod_{c\ne b}g_{c0}
 =\prod_cg_{c0}+\sum_b p_bd_b\prod_{c\ne b}g_{c0},
\]
since \(\sum_b p_b=1\) and the job is in one destination only.
Expanding the product on the right gives these terms and
additional nonnegative terms of degree at least two in the \(d_b\).
Before fixing the job the corresponding local conditional
expectation is \(g_{b0}+p_bd_b\); after fixing it, only the
chosen destination uses \(g_{b1}\). Thus the
expected estimator after the next fixing is at most its current value,
where the expectation here is over the single exclusive choice for
this job. We do not apply the auxiliary model to that choice.
Summing the inequality over all slots, at least one positive
probability destination has resulting estimator at most the
current value. After all jobs are fixed, expectations equal
their actual values. At a slot of combined overflow at least
\((\eta+6a)T\), the term of the estimator is at least
\[
 \exp(-\lambda(\eta+6a)T+\lambda Z_0(t)+
                         \lambda\sum_{b>0}J_b(t))\ge1
\]
by Step 2. Thus achieving a final estimator strictly below one
suffices.

\textit{Step 6: implement the deterministic choice in bit time.}
The conditional local expectations are efficiently evaluable. Each
summand in $\mathbb E \Psi_b(t)$ depends on an exponential of a linear
form in the independent Bernoulli variables for that cell.
For instance, in the summand indexed by job $i$ and cell $b$,
the coefficient of $X_{jb}$ is
$c_{jb}(\vartheta_b\mathbf 1_{\{l_i\in I_j\}}+
\lambda\mathbf 1_{\{t\in I_j\}})$, and the constant term is
$-\vartheta_b K_b$. Thus evaluating a term requires the active
sets at two slots, both obtainable directly from the input. The leading
$X_{ib}$ fixes that variable to one with its conditional probability.
Every other unfixed variable of coefficient $z$ contributes the
factor $1-p+p\exp(z)$. Fixed variables give deterministic factors.
$\Psi_0$ has the same factorization without the leading indicator.
Thus only polynomially many arithmetic operations and exponential
evaluations are needed per candidate choice. For fixed $a$, each
positive exponent contributed by a single job is $O_a(1)$, since
$\vartheta_b c_{ib}\le a/16$ and $\lambda c_{ib}\le\widehat\beta$ in an eligible
ordinary cell and $\lambda h_i\le a$ at destination zero. All local
products are bounded by $\exp(O_a(n))$ and a product over cells by
$\exp(O_a(n(F+1)))$ up to polynomial factors. The input exponents
are rational of polynomial bit length. Directed rational interval
arithmetic with polynomial precision evaluates the complete estimator
to absolute error at most $1/(16(n+1))$. For an explicit justification, every exponent in these products
has absolute value bounded by a polynomial in \(n,S,m,F\):
the terms involving \(\vartheta_b K_b\) have size
\(O(a/\widehat\beta)\), positive job coefficients are bounded as above,
and \(\lambda(\eta+6a)T\le m\). All rational coefficients and
probabilities have polynomial binary length. One can approximate
\(e^z\) with error \(2^{-p'}\) for such a rational exponent \(z\)
using Taylor's series for \(e^{z/k'}\), with
\(k'=\lceil\max(1,|z|)\rceil\), followed by multiplication
\(k'\) times. Inside the Taylor series \(|z/k'|\le1\);
the tail after degree \(r\) has absolute value at most
\(3/(r+1)!\). Thus a polynomial number of terms and guard bits
suffices for polynomially many output bits of precision.
More explicitly, a product of \(P'\) factors of magnitude at
most \(U'\ge1\), each approximated within \(\delta\le1\),
has error at most \(P'\delta(U'+1)^{P'-1}\) by telescoping
the product. The logarithm of \(U'\) is polynomially bounded;
sums contain polynomially many such terms. Hence choosing
\(-\log_2\delta\) polynomially large achieves the required
absolute error for the full estimator in polynomial bit time.
Terms are nonnegative, and normalized height factors $\lambda h_i$ for all
included summands are bounded, so these bounds do not rely on cancellation.
At each step choose a positive-probability destination minimizing the
computed approximation. For any candidate, the computed estimator differs from the
exact one by at most \(1/(16(n+1))\). In comparing the computed
minimum to a candidate whose exact estimator does not increase,
there are two such errors. The exact estimator thus increases
by at most \(1/(8(n+1))\) per fixing. Since there are at most
\(n\) jobs, the final value is less than
\(1/4+n/(8(n+1))<1\). The overflow bound follows from Step 5,
and the ordinary-cell bound follows from Step 1. All jobs not
explicitly placed now have exactly one integral destination.
\end{proof}

\paragraph{Packing the integral assignments.}
Apply Lemma~\ref{weighted} in each cell. Its output height
is at most $(1+3a+a/2)W_b\le(1+a)(1+3a)W_b$.
If overflow is nonempty, use the same lemma with $W=(\eta+6a)T$.
All its requests have height below $aT/m$. By the definition of $m$,
$1/m\le\beta$ and $1/m\le\lambda_0/p^2$. Since
$W=(\eta+6a)T\ge aT$, these imply, respectively,
$aT/m\le\beta W$ and $aT/m\le\lambda_0 W/p^2$. Thus $s=p$ and the packed
height is at most $(1+32/p+a/2)W\le(1+a)W$.
Dilate the main grid by $(1+a)(1+3a)$. Keep every explicit
request with its true height at the bottom of its dilated
reservation. The protected cells fit all their assigned
requests and overflow occupies a separate strip above.
For clarity, the following table records the load and height
budgets at each stage. The first three rows concern charged loads
in ordinary cells and true loads in overflow; the last row
concerns actual geometric packing heights.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Stage & Cell of width $W_b$ & Overflow\\
\midrule
Fractional comparison & $W_b$ & $(\eta+3a)T$\\
Rounded profiles and LP & $(1+a)W_b$ & $(\eta+4a)T$\\
Integral destinations & $(1+3a)W_b$ & $(\eta+6a)T$\\
Packed height & $(1+3a+a/2)W_b$ & $(1+a)(\eta+6a)T$\\
\bottomrule
\end{tabular}
\end{center}
Let \(\alpha=(1+a)(1+3a)\). If a cell was \([z,z+W_b)\),
translate its local packing into \([\alpha z,\alpha(z+W_b))\).
Explicit rectangles are also dilated, with each original request
placed at the bottom of its enlarged reservation. All cells
and explicit reservations are compatible at every time by the
window tests, and the overflow has its own strip. The main and
overflow heights together are at most
\((1+a)(1+3a)T+(1+a)(\eta+6a)T\).
The first successful trial has $H\le(1+a)\OPT$, so the
total height is at most
\[
 (1+a)^2(1+4a)(1+\eta+9a)\OPT
 \le (1+\eta+24a)\OPT\le(1+\varepsilon)\OPT .
\]
Indeed $(1+a)^2(1+4a)\le e^{6a}\le1+7a$,
where the last inequality follows from $e^{6a}-1\le6ae^{6a}$
and $a\le1/128$. Expanding the remaining product gives
$(1+7a)(1+\eta+9a)=1+\eta+a(16+7\eta+63a)\le1+\eta+24a$,
using $\eta\le1/2$ and $a\le1/128$. Finally
$\eta+24a\le\eta+48a\le\varepsilon$.

For integral input heights simply round all computed bottoms down.
Nonnegativity is preserved. For every pair of jobs with overlapping
lifetimes, their rational address intervals were disjoint, so they
satisfy one of the two possible vertical orders.
If $y_i+h_i\le y_j$ then
$\lfloor y_i\rfloor+h_i\le\lfloor y_j\rfloor$.
Every overlap constraint survives and the height does not increase.
This proves the approximation and integrality claims of
Theorem~\ref{thm:main}.

\section{Bit complexity and proof of Theorem~\ref{thm:main}}\label{sec:time}
We now collect the running time for the original instance with
\(n\) jobs of total binary length \(\LL\). Recall
\(D=\max\{2,\lceil1/(\varepsilon-48a)\rceil\}\),
\(Q=\lceil\log_2(n+2)\rceil\), and
\(\ell=1+\lceil\log_2(d+1)\rceil\), where \(d=O(Q)\) is
the depth bound. Hence \(Q=O(\log n)\) and
\(\ell=O(1+\log\log(n+3))\). All constants in the following
asymptotic expressions are absolute unless indicated otherwise.

\paragraph{Step 1: number of choices of heights and grids.}
Put \(S=1/a\). The definitions give
\[
\begin{aligned}
 p&=\Theta(S),& \lambda_0^{-1}&=O(S^2\log^2(2S)),\\
 \beta^{-1}&=O(S^2\log^4(2S)),& B&=O(S^3\log^4(2S)),\qquad P=O(S^2).
\end{aligned}
\]
Hence \(m=S^{O(1)}Q\) and
\(M=F_{\max}+1\le S^{O(1)}B^{D-1}Q\).
There are at most \(2+2S\log N\) trial heights, using
\(\ln(1+a)\ge a/2\), and \(D^m\) row choices per trial.

\paragraph{Step 2: sizes of the lists and their descriptions.}
A grid with ratio \(1+u\), \(0<u\le1\), up to a factor
\(V\ge1\) has at most \(2+2u^{-1}\ln V\) successive
powers, since \(\ln(1+u)\ge u/2\).
This gives $G=O(S\log(2Sd))$ and
$G_i=O(S(1+\log S+i))$. For the latter bound, apart from the first
positive grid value a rounded power reaching $u_iW$ has unrounded
value at least $u_iW/2$ if $u_i W\ge2\tau_W$. Otherwise the full
grid bound suffices since $d=O(2^{4i})$ in that case.
The number of block boundaries for precision $i$ is at most
$O(S2^{4i}\ell)$. Thus the coefficient in the universe bound
for ordinary records is polynomial in $S$, and the local and inherited weight bounds are at most
\(S^{O(1)}B^{D-1}Q\ell\). To see the latter explicitly, recall the
bound on the sum of the precision indices,
\(29M\). Multiplying it by the
maximum number of ordinary levels \(G\) bounds their
weighted contribution. For exceptional records, their number
per destination is bounded by
\(1+G_i=O(S(1+\log S+i))\); after multiplication by \(\ell\),
their total weight is at most a polynomial in \(S\) times
\((M+F_{\max})\ell\). Thus both contributions are bounded
by \(S^{O(1)}B^{D-1}Q\ell\).
The median recurrences introduce only absolute constant factors.
Each exceptional record takes $O(\ell+S\log S)$ bits. Its weight
is at least $\ell$, so these records also use at most
$S^{O(1)}B^{D-1}Q\ell$ bits. The path, windows and rectangles obey the
same estimate by $d=O(Q)$ and the bound on $F_{\max}$.

In summary the following bounds refer to a fixed trial height
and fixed row levels.
\begin{center}
\begin{tabular}{@{}lp{.40\linewidth}@{}}
\toprule
Part of description & Number of bits or log of number of choices\\
\midrule
Path of pivots and child choices & \(S^{O(1)}B^{D-1}Q\ell\)\\
Explicit rectangles and reservation windows & \(S^{O(1)}B^{D-1}Q\ell\)\\
Directional initial values and local pivot levels & \(S^{O(1)}B^{D-1}Q\ell\)\\
Exceptional changes (local and inherited) & \(S^{O(1)}B^{D-1}Q\ell\)\\
Ordinary changes (weighted subset enumeration) & \(S^{O(1)}B^{D-1}Q\ell\)\\
\bottomrule
\end{tabular}
\end{center}
All bounds include choices of source nodes where needed.
The number of distinct table entries and of local choices for
each entry is therefore at most \(2^{S^{O(1)}B^{D-1}Q\ell}\).

\paragraph{Step 3: bit complexity of each transition and the rounding.}
All powers for comparing coordinates and rounding values have
exponents polynomial in \(S\) and \(d\), since \(2^\ell=O(d)\).
More explicitly:
\begin{itemize}
\item The address grid has at most $F_{\max}+1$ possible bottom
coordinates, given by multiples of the rational $w_D$.
The denominator of $w_D$ includes $mPB^{D-1}$, whose binary
length is $O(\log m+D\log B)$ in addition to the bits of $T$.
Trial heights are powers of $1+a$ with exponents $O(S\log N)$.
\item The public coordinate lists are computed by comparisons with
$(1+u_i)^j$ for $j=O(S2^{4i}\ell)$, which is
$O(Sd^4\ell)$. For the value grid, $q^j$ needs
$j=O(S\log(2Sd))$. Numerators and denominators of these powers
have polynomial binary length in $S,d$; the algorithm need not
approximate logarithms. The normalized values and inherited
initial sums are integer multiples of $a/(64d)$, with multipliers
at most $128Sd$ under the load caps.
\item The full ordinary-record universe over all ages and precisions
has cardinality at most
$O(S^{C}M\ell(d+1)\sum_{i=0}^\ell 2^{4i})$
for an absolute constant $C$, hence is polynomial in $S,M,d$.
Ordinary subset prices are integers of size $O(d+\ell)$.
Aged weights use rational powers $(6/5)^j$, $j\le d$, with
$O(d)$ bits per numerator and denominator. No comparison-only
error values appear in the actual table.
\item Each local LP has at most $n(F+1)$ variables and
$O(n(F+1))$ constraints. All coefficients are rational charges
or load-grid values. Polynomial-time rational LP feasibility returns a point of polynomial
encoding length. To see the size bound more concretely, all variables
lie in $[0,1]$, so a nonempty feasible polytope is bounded and has a vertex.
Clear denominators in each constraint; the bit length of each resulting
integer is at most a polynomial in the dimension and in the original
coefficient bit length. If the number of variables is $r$ and the
cleared coefficients have at most $b'$ bits, Cramer's rule expresses
each coordinate of a vertex as a ratio of determinants. The absolute
values of these determinants are at most $r! 2^{rb'}$ by the determinant
expansion, so their bit lengths are $O(r\log(2r)+rb')$. Thus neither
the LP witness nor its coefficients need exponential encoding lengths.
\end{itemize}
For fixed accuracy all enumerated integer indices of the dynamic
program and all normalized grid multipliers are polynomially bounded
in $n$. More generally their bounds are polynomial in $S,F_{\max},n$.
The dyadic band indices used for grouping very small requests in
Section~\ref{weights} are different: they are bounded by the binary
length of the numerical input and parameters, not necessarily by a
polynomial in the number of requests alone.
The original rational heights and addresses may have exponentially
large numerical values in their binary encoding; the algorithm
uses their polynomial bit lengths rather than their magnitudes.
The same distinction is necessary for the exact rational powers
used in computing the time partitions: their numerators and
denominators may have large numerical values, but they have only
polynomially many bits. For example, raising a rational with
$O(\log S+\ell)$ bits to an integer power $O(Sd^4\ell)$ creates
an unreduced numerator and denominator with at most
$O(Sd^4\ell(\log S+\ell))$ bits. We never iterate over the
numerical values of these integers. The combinatorial indices,
counts and normalized stored load multipliers, by contrast, are
polynomially bounded as numbers in $n$ for every fixed accuracy.

Rational arithmetic and linear programming~\cite{schrijver} therefore
take time polynomial in $\LL,S,F_{\max}$ per transition, using
solutions of polynomial encoding length. The estimator evaluation
in Section~\ref{sec:round} has the same polynomial dependence.
Indeed the maximum normalized exponent per indicator is bounded
by a constant and all products have polynomially many factors.
The local box constructions and rational address reconstruction are polynomial in these parameters as well.
\paragraph{Step 4: combine the bounds.}
The number of trial heights is \(O(S\log N)\), and the number
of row choices is \(D^m\). There are at most
\(2^{S^{O(1)}B^{D-1}Q\ell}\) entries and at most that many transitions
per entry. Each transition costs \(\operatorname{poly}(\LL,S,F_{\max})\).
Traversing the accepted tree and derandomizing the assignments
adds a polynomial term of the same parameters.
Multiplying two bounds of the form \(2^{S^{O(1)}B^{D-1}Q\ell}\)
merely adds their exponents. The other parameter-dependent
factors, including \(D^m=2^{m\log D}\), are absorbed in the same
bound since \(m\le S^{O(1)}Q\) and \(\ell\ge1\). Since \(Q=O(\log N)\) and \(\ell=O(\Lambda)\), the total bit time is
\[
  \LL^{O(1)}2^{S^{O(1)}B^{D-1}\log N\,\Lambda}
  =\LL^{O(1)}N^{S^{O(1)}B^{D-1}\Lambda}.
\]
As \(k=1/\varepsilon\to\infty\), the choice of parameters gives
\(S=\Theta(k\log(2k))\) and \(D=(1+o(1))k\). Therefore
\[
 \log_2\big(S^{O(1)} B^{D-1}\big)
 \le O(\log S)+(D-1)(3\log S+4\log\log(2S)+O(1))
 =(3+o(1))k\log k.
\]
One can also keep the lower-order logarithmic factors. Write
$D-1=k+O(k/\log(2k))$. Raising $B$ to the additional
$O(k/\log(2k))$ levels costs at most
$2^{O(k)}$, because $\log B=O(\log(2k))$. The factor
$S^{O(1)}$ is likewise absorbed into $2^{O(k)}$. We have $S=\Theta(k\log(2k))$ and
$B=O(k^3\log^7(2k))$. Substituting these into the expression
$S^{O(1)}B^{D-1}$ gives
\[
 f(k)\le 2^{O(k)} k^{3k}\log^{7k}(2k).
\]
In particular \(f(k)\le k^{(3+o(1))k}\), with the polynomial
factor in \(\LL\) having an absolute exponent. The factor
\(\LL^{O(1)}\) cannot in general be omitted for arbitrary binary
encoded inputs.

\paragraph{Proof of Theorem~\ref{thm:main}.} The first trial at least $\OPT$ succeeds by Sections~\ref{sec:structure}--\ref{sec:encoding}.
Every successful trial yields fixed addresses by Section~\ref{sec:round}. Lemma~\ref{weighted} provides their local geometric packings.
The bound there at the first successful trial proves the approximation
claim and completes the proof of Theorem~\ref{thm:main}.

\paragraph{Summary of the algorithm.}
\begin{enumerate}
\item Sort the lifetimes' endpoints, compute \(L\), and enumerate trial
heights \(H=L(1+a)^r\) in increasing order.
\item For each trial enumerate the level of every address row. Construct
the cell boundaries and the parameters in Section~\ref{sec:alg}.
\item Starting at the full time range with empty inherited data, enumerate
the possible pivots, explicit rectangles, reservation windows and rounded
profiles. Discard infeasible choices by \eqref{eq:capacities}, \eqref{eq:lp}, the geometric checks
and the encoding bounds in Section~\ref{sec:encoding}. Evaluate the
children recursively, storing the result for each table entry. A node
succeeds if one transition has two successful (or empty) children.
\item Reject a trial only if every row choice fails. Otherwise recover
one successful search and solve its local linear programs to obtain
the fractional assignment.
\item Fix the assignments by Lemma~\ref{lem:chronological-alteration},
pack each cell and the overflow as in Section~\ref{sec:round}, and
return the resulting addresses. For integral input heights round the bottoms down as described there.
\end{enumerate}

\section{Conclusion}
We obtain a deterministic approximation scheme with running time
\(\LL^{O(1)}n^{f(1/\varepsilon)\log\log n}\), with \(f(k)\le k^{(3+o(1))k}\)
for \(n\ge4\). It serves every job, with a fixed contiguous address
interval throughout its lifetime. The scheme is quasipolynomial for
fixed accuracy, but not a polynomial-time approximation scheme by this
analysis. The compression argument uses two properties.
The requests assigned at a separator form a clique, so their
load changes in only one direction on either side. In addition,
the total demand of the input active at a slot is bounded by the
trial height. The first property holds for path packing with
optional requests. There the second may fail, and the lists of
coordinates must be reconsidered.

Theorem~\ref{thm:small-main} also improves the relative error above peak
load to $O(x^{1/4}\sqrt{\log(2/x)})$. Can one approach the exponent $1/2$ suggested
by the lower bounds of Buchsbaum et al.? For the running time of the QPTAS,
$B$ has one factor $1/a$ due to explicit rounding and two inverse powers
of $a$ from the small-request cutoff (up to logarithmic factors).
An improved height-dependent grouping and rounding bound could reduce the
coefficient three in $k^{(3+o(1))k}$. No such improvement is claimed here.

Can the pivot paths, windows, explicit rectangles and inherited upper
profiles all be encoded and enumerated jointly with $O_a(\log n)$ bits?
Shortening the explicit rectangles alone would not suffice, since each
of the other components may also contribute a $\log\log n$ factor.
A full improvement would lead to a polynomial-time approximation scheme.
Can the deletion tests in the PTAS for UFP~\cite{gmw} be adapted to bound
removed load at every slot rather than only lost profit? Can the number of
rows be reduced while still controlling overflow at every slot?
A polynomial-time approximation with ratio strictly below two
on unrestricted inputs remains a natural target. A varying grid
level over time could reduce the number of globally chosen rows,
but explicit rectangles crossing a level change would require new
compatibility conditions. Other open questions concern cyclic
lifetimes, time-dependent address capacities and allocation into
several memory banks. For a fixed number of identical banks,
one could run the construction on separate groups of rows and
allocate an overflow strip to one bank after reducing the internal
accuracy in proportion to the bank count. This requires a
structural witness and explicit placement tests respecting bank
boundaries; we do not claim a new theorem for these variants.

\paragraph{Funding.}
Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research
Foundation) -- Project number 453769249,
\href{https://gepris.dfg.de/project/453769249/8?lang=en}
{\emph{Fine-grained complexity and algorithms for scheduling and packing}}.

\paragraph{AI Use.}
The author developed the approximation scheme with the assistance of
ChatGPT (Astra 6.2 and Astra 6.3). AI assistance was used in developing
the algorithm and the subsequent improvements in its running time,
as well as in combining, checking and editing the versions of the manuscript.

\clearpage
\appendix
\section{Grouping unit requests}\label{units}
The only purpose of this appendix is to prove the pointwise
bound used in Section~\ref{weights}. The requests have unit
height. A row inside a box now means a single unit of address
space. A row can hold successive requests provided that their
lifetimes are disjoint. The difficulty is to avoid paying for
unused rows once per recursive level. We use the elementary slots
of the input lifetimes, as in Section~\ref{sec:alg}. The enclosing
lifetime of a nonempty family (its temporal hull) is the interval
from its earliest start to its latest end. All newly constructed
boxes have such lifetimes; in particular they introduce no new time
coordinates. To prove the lemma, we first explain what can be done
for requests that contain one common slot. We then explain how to
combine these local constructions without accumulating a separate
large additive error at each recursive call.

We give an alternating construction based on
the common-slot method of Buchsbaum et al.~\cite{bk}.
\begin{lemma}[Unit boxing with two alternating collections]\label{lem:unit}
For unit requests and integers $b,s\ge2$, one can construct boxes
of height $b$ with
\[
    L_{\rm boxes}(t)\le(1+4/s)L_{\rm in}(t)
                +2^{15}bs\log_2^2(2bs^2)
\]
in time polynomial in the input length, $b$ and $s$.
\end{lemma}
\begin{proof}
\textit{Requests sharing one slot.}
First consider a family $Y$ through a common slot $t_0$. Set aside the
first $bs^2$ jobs by increasing start and then the first $bs^2$
remaining jobs by decreasing last slot, or as many as are available.
Break ties by input order. Call the two sets taken aside the
\emph{residual jobs}; there are at most $2bs^2$ of them. On the
rest alternate the following two operations until no job remains.
\begin{enumerate}
\item Choose the next $bs$ remaining jobs with earliest starts.
Order this set by decreasing last slot and partition that order into
consecutive batches of $b$ jobs.
\item Choose the next $bs$ remaining jobs with latest last slots.
Order this set by increasing start and partition that order into
consecutive batches of $b$ jobs.
\end{enumerate}
A set of up to $bs$ jobs chosen in one operation is called a strip
in this appendix. A strip is simply a set of jobs, not an address
region. If fewer than $bs$ jobs remain, take them all. The last batch
of a short strip may contain fewer than $b$ jobs. Give each nonempty
batch a box of height $b$ on its temporal hull, with one row per job.
Because all these jobs contain $t_0$, the box is live at a slot if
and only if at least one of its jobs is live there. Its waste at a
slot is the number of its $b$ rows not occupied there (zero if the
box is absent).

We show that at every slot $t$, the total waste in the boxes of
this construction is at most $4z/s$, where $z$ is the number of
jobs of the whole family $Y$ active at $t$, including residual jobs.
First suppose $t\le t_0$. If any box is live, an ordinary job is
active, so all of the $bs^2$ jobs initially set aside by earliest
start have started and are still active. If that first set has fewer
than $bs^2$ jobs, there are no ordinary jobs at all. Thus in the
nontrivial case $z\ge bs^2$.

The strips selected by earliest start occur in increasing start order,
in the following sense: all starts of an earlier such strip are no
later than any start in a later such strip. This holds even though
other strips are removed between them, because the next selection is
from the remaining jobs. Hence all fully started strips of size $bs$
have zero waste at $t\le t_0$ (every batch is full and every job is
active), and all not-yet-started strips have zero waste. At most one
strip can have both started and unstarted jobs, or be the short last
strip if that one is live. It contains at most $s$ boxes and hence
wastes at most $bs$ rows.

Each strip selected by latest last slot is grouped in increasing
start order. On the left of $t_0$ its active jobs form a prefix of
that order, so only one batch can waste rows: either the partly
started batch or the short last batch. It wastes at most $b$ rows.
If such a strip is live, all earlier earliest-start strips (prior to
its selection) have started, since every selected start in those
strips is at most the start of this live job and their jobs also
contain $t_0$. Those earlier strips are full; a short strip ends
the entire process. As the two strip types alternate, the number
of contributing latest-end strips is at most $z/(bs)+1$ (this
bound also covers the final short strip). The total waste is at most
$bs+b(z/(bs)+1)=bs+z/s+b\le4z/s$, since $z\ge bs^2$ and $s\ge2$.

For $t\ge t_0$ read the end slots in decreasing order instead.
The second residual set supplies $bs^2$ active jobs whenever any
ordinary box is live. The latest-end strips now play the role of
fully active or partly active strips; at most one such strip wastes
up to $bs$ rows. An earliest-start strip is grouped by decreasing
end, so it wastes at most $b$ rows. The only difference in the count
is that an earliest-start strip may occur before the first latest-end
strip. The number of contributing earliest-start strips is bounded
by $z/(bs)+2$. Consequently the waste is at most
$bs+z/s+2b\le4z/s$, again using $z\ge bs^2$ and $s\ge2$. The
argument includes the pivot itself. This proves the claimed pointwise
bound for the ordinary boxes, leaving only the residual jobs to place.

Applying this procedure separately at every pivot would leave
a new residual family at each depth. To reuse its vacant rows, use two
collections of auxiliary boxes. Every new auxiliary box also has
height $b$ and lifetime equal to the hull of its initial jobs.
An auxiliary row can later receive more jobs within that lifetime.
The boxes of the preceding strip construction are kept separate
and never reused.

\paragraph{Alternating the two collections.}
The invariant at entry to a nonempty recursive call with range $J$ is
as follows:
(i) each row of the collection that will receive new jobs has a constant
state throughout $J$;
(ii) all earlier assignments in either collection remain feasible;
(iii) all remaining jobs of this call have lifetimes wholly contained in $J$.
The three possible states of a row at a slot are \emph{absent} (the
box is not live), \emph{occupied} (one of its assigned jobs is live),
and \emph{vacant} (the box is live but no assigned job is live).
In particular a row that is absent throughout $J$ must not be used
for a job in $J$: we do not extend the lifetime of an existing box.
The vacancy bound will be proved separately. The invariant holds at the root
with empty collections. At depth $i$ in a recursion on time ranges, write only to collection
$i\bmod 2$. Call it the current collection. At the start of this
call each row of the current collection is absent, occupied or
vacant throughout the range. This holds initially for the two
empty collections. Mark all interior slots of the range where
any row in the \emph{other} collection changes between these three
states from the preceding slot. Mark one occupied slot of any
remaining input job to guarantee progress. Calls without remaining
jobs are skipped.

Assign all jobs hitting marks to groups, called cohorts here, by
balanced recursion on the ordered marks. Take the jobs covering the
middle mark as the first cohort. Remove that mark and those jobs.
Every remaining job avoids the middle mark, so is wholly on one side.
Continue independently on the two sides with their own remaining
marks. A cohort consists only of jobs containing its source mark;
jobs avoiding all marks are left unassigned by this process. If there are $\mu$
marks, at most $c_{\mu}=1+\lceil\log_2(\mu+1)\rceil$ levels of cohorts
occur. Cohorts on one level have pairwise disjoint temporal hulls, since
their ranges are separated by marks removed at earlier levels of
this balanced recursion. This additional recursion on the marks is
not the main recursion on gaps: all its cohorts are processed within
this one call, with the same current collection of auxiliary boxes.
Apply the common-slot construction to each. It remains to place
at most $2bs^2$ residual jobs per cohort. Only these residual jobs
use the current collection. After the placements, recurse in the
gaps between marks, including the two end gaps, on the jobs still
unassigned. The collection to be used next is constant on each
gap because it was marked and then left untouched. This proves (i) for each child. All newly assigned jobs use rows that
were vacant throughout the call or new boxes, so existing assignments
remain feasible, proving (ii). The jobs not hitting any mark avoid all
marks and, by consecutiveness of their lifetimes, lie entirely in one gap,
proving (iii). Calls in separate gaps cannot interfere because they occupy
disjoint time ranges.

\paragraph{Filling vacancies.}
Let $\nu$ be the number of vacant rows in the current collection.
Give each cohort level a disjoint set of $2f$ such rows, where
$f=\lfloor \nu/(2c_{\mu})\rfloor$. This is possible because there
are at most $c_\mu$ levels and $2fc_\mu\le\nu$. The same rows
can be used again for different cohorts on that level because their
hulls are disjoint. Every chosen row is vacant throughout the call
at entry; using disjoint row sets prevents conflicts even between
cohorts of different levels. For each cohort, put its first
$f$ residual jobs by increasing start in these rows and then the
first $f$ remaining by decreasing last slot, stopping when exhausted.
Use one row for each job: reserve the first $f$ chosen rows for the
earliest starts and the other $f$ for the latest ends. For example,
if $\nu=21$ and $c_\mu=3$, then $f=3$; give each of the three
levels six rows, leaving three initially unallocated. Every cohort
of a given level can put its three earliest residual jobs and the
three latest of its remaining residual jobs in these six rows. Sort the rest by increasing start, make
strips of $bs$ jobs and group each strip by decreasing last slot
into batches of $b$, permitting a short last strip and short final
batch. Each batch opens one new auxiliary box on its temporal hull.

At a slot before the cohort pivot, at most one strip can be partly
started or be a short started last strip. It wastes at most $bs$.
All full started strips have no waste. At or after the pivot there
are at most $2s$ strips, since the total residual family has at most
$2bs^2$ jobs, and a strip contains $bs$ jobs except possibly the last.
Each wastes at most $b$ by the end ordering within a strip. Thus the
new auxiliary waste is at most $2bs$ per cohort.

Crucially, if any newly opened box of this cohort is live at a slot,
at least $f$ of the previously vacant rows are now occupied there.
A new box is opened only if residual jobs remain after both selections,
so in this case exactly $f$ earliest and $f$ latest jobs were put in
old rows. Before the pivot, some job of the new box has started,
so the $f$ earliest residual jobs must also have started. They have
not yet ended, because they contain the pivot. After the pivot, a
job of the new box is still live, and the $f$ latest jobs selected
from the remaining residual jobs have last slots no earlier than
its last slot. They have all started before or at the pivot, so they
are still live. At the pivot both groups are present.
Thus in either case at least $f$ old rows are no longer vacant at
this slot. This reasoning also covers $f=0$.

\paragraph{The recurrence.}
We first bound the number of marks. A gap passed to a child contains
no mark of the current call. At entry to the current call, the collection
we write to was constant on its whole range. Hence in a gap, changes
in this collection can only come from the residual jobs just placed
and their new boxes. The child will mark changes in precisely this
collection, since it is the child's other collection.
Every such job and every new box meets a mark outside the gap.
On one cohort level at most two cohort hulls can reach into the
gap, one from either side. Indeed each hull contains a mark outside
the gap; two disjoint hulls both extending into the gap from its
left would both contain its first slot, which is impossible.
The same holds from its right. Each of these cohorts contains at
most $2bs^2$ residual jobs and opens at most $2bs^2$ boxes.
Each such job or box contains a mark outside the gap, so its lifetime
has at most one boundary strictly inside the gap. A new box can change
many rows at a boundary, but that produces only one marked coordinate.
Together with the one extra mark ensuring progress this gives
\[
                 \mu_{\rm child}\le 1+8bs^2 c_{\mu} .
\]
Starting at $\mu=1$ gives $c_{\mu}\le C_0=16\lceil\log_2(2bs^2)\rceil$
by induction. For the numerical step put $A=2bs^2\ge16$ and
$u=\lceil\log_2 A\rceil\ge4$. If $c_\mu\le C_0=16u$, then
$2+8bs^2C_0=2+4AC_0\le8AC_0$.
It follows that
$1+\lceil\log_2(2+8bs^2C_0)\rceil\le 5+u+\log_2 C_0
=9+u+\log_2 u\le16u=C_0$.
Thus the induction holds for every child.
Next bound the number of vacant rows of the two collections.
Fix one slot of the current call. Its old number of vacant rows in
the current collection is $\nu$ by the constant-state invariant.
If no new auxiliary box is live at this slot, the vacancy count
cannot increase: we only occupy more old rows. Otherwise at least
$f=\lfloor\nu/(2c_\mu)\rfloor$ of the old vacant rows are occupied,
by the preceding argument for any one live new box. The waste of all
new boxes at the slot is at most $2bs c_\mu$, because each cohort
has waste at most $2bs$ and at most one cohort per level can be live
there. Consequently the new vacancy count is at most
\[
 \nu-\lfloor \nu/(2c_{\mu})\rfloor+2bs c_{\mu}
         \le (1-1/(2C_0))\nu+1+2bs C_0 .
\]
Set $U=2C_0(1+2bsC_0)$. If $\nu\le U$ at entry, the displayed
bound is at most $(1-1/(2C_0))U+1+2bsC_0=U$; if no new box is
live at the slot, the old bound $U$ is unchanged or improved.
There are no vacant rows initially. Since the other collection is
not modified in this call, induction over the calls proves that at
every slot each collection has at most $U$ vacant rows after any
completed call. Calls in disjoint gaps cannot change this estimate
at the same slot. The total unused load in the two collections is
at most $2U=4C_0(1+2bsC_0)$. The ordinary strip
waste sums to at most $4L_{\rm in}(t)/s$ by disjointness of the
cohorts as job sets: a job hitting a mark is removed and never
assigned to another cohort in the main recursion. Every input job
is ultimately assigned to one row of one box. At a fixed slot, the
sum of the heights of live boxes is exactly the number of active
input jobs plus the number of vacant rows in live boxes. The latter
consists of the ordinary strip waste and the unused load of the two
auxiliary collections. Consequently
$L_{\rm boxes}(t)\le L_{\rm in}(t)+4L_{\rm in}(t)/s+2U$.
Since $C_0\le32\log_2(2bs^2)$, the bound
$2U=4C_0(1+2bsC_0)\le2^{15}bs\log_2^2(2bs^2)$ follows by
substitution (use $bs\ge4$ and $\log_2(2bs^2)\ge4$).

For time complexity, every nonempty call removes at least one job,
because we inserted a mark in a remaining job. Therefore there are
at most as many nonempty calls as input jobs. Every new box contains
at least one previously unassigned job and is opened at most once;
the number of boxes is at most the number of jobs. At most $b$ rows
per box are stored. The marking, sorting, assignment to cohorts and
vacancy computation can all be implemented by scanning the finite
slot list and the row list, with polynomially many operations in the
number of input jobs, $b$ and $s$. This proves the lemma.
\end{proof}

\end{document}